\documentclass[12pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[textwidth=142mm,textheight=215mm,centering,headheight=15pt,headsep=6mm,footskip=10mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{14,69,87}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Spanning lattice grids by flats of arbitrary dimension},pdfauthor={David Ganz}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}

\newcommand{\vol}{\operatorname{vol}}

\newcommand{\Span}{\operatorname{span}}

\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\cl}[1]{\left\lceil #1\right\rceil}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hex}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title{\bfseries\color{ink} Spanning lattice grids by flats\\of arbitrary dimension}
\author{David Ganz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
In the three-dimensional grid of side $n$, select points so that
each unselected point lies on a plane spanned by three noncollinear
selected points. We bound the minimum between $c n^{3/7}$ and
$C n^{3/7}\log(2n)$. The logarithm disappears for coverage of any
fixed positive fraction less than one.

More generally, a selection covers its own points and each target on
at least $t$ distinct $k$-flats, each containing a selected affine
copy of the $k$-dimensional grid of side $r$. For $1\le k<d$ put
$D=d+dk-k$. The sharp cost of covering a fixed positive fraction
less than one of the $d$-dimensional grid is, up to constant factors,
\[
 \min\{n^d,\ n^{d(d-k)/D}r^{kd^2/D}t^{d/D}\}.
\]
Full coverage costs at most an additional logarithmic factor. The
upper construction can use a prescribed interior ball in the sparse
range. For fixed $r$ the fixed-fraction law holds inside every positive-density
subset of the grid. For $k=t=1$ we remove the logarithm for full
coverage, uniformly over $2\le r\le n$, even when the witness on
each line must be an arithmetic progression of $r$ selected points.

The proof combines polynomial partitioning with counts of rational
subspaces through prescribed residues. Controlling the last successive
minimum of their integer lattices allows a whole affine grid to fit
inside a prescribed ball.
\end{abstract}

\section{From planes to several witnessing flats}\label{intro}

Suppose that $s$ points have been marked in $[n]^3$, where
$[n]=\{1,\ldots,n\}$. Each triple of noncollinear marks determines
a plane. How small can $s$ be if the union of those planes is to
contain every unmarked point? Write $D^{\rm pl}(n)$ for this
minimum. Our first result concerns a question in
\cite[Problem 15.13]{ganz}.

\begin{theorem}\label{plane}
There are absolute positive constants $c,C$ such that
\[
 c n^{3/7}\le D^{\rm pl}(n)\le C n^{3/7}\log(2n).
\]
For every fixed $0<\theta<1$, the minimum for coverage of at least
$\theta n^3$ points, counting the marks, is of order $n^{3/7}$.
\end{theorem}

This determines the proposed exponent $3/7$. For full coverage the bounds still differ by a logarithmic factor. The difference
between the two conclusions concerns the last step of the upper
bound. A single randomly translated array suffices with positive
probability at each individual target. To reach all targets with the
same selection we must control many residue classes simultaneously.

The elementary heuristic in \cite{ganz} suggests where to split the
plane count. A plane through three noncollinear grid points has a
primitive normal, unique up to sign. A normal of length $h$ permits
roughly $n^2/h$ grid points on the plane in the favorable case.
There are $O(H^3)$ normals of length at most $H$, each supporting
at most $s/3$ parallel spanned planes. Over all normal lengths
there are at most $\binom{s}{3}$ planes. Balancing the two counts
suggests $H=s^{2/3}$ and a total population of order at most
$n^2s^{7/3}$. We justify the population estimate, including planes
with sparse integer points, in Section~\ref{lattices}.

The converse problem is subtler. Consider marking points congruent
to a single vector modulo a prime $p$ of order $n^{6/7}$. A normal
of length $O(p^{1/3})$ may solve the necessary congruence without
providing even three noncollinear marks in the cube on the desired
plane. We need two independent integer steps of length $O(p^{1/6})$
before multiplication by $p$. This asks for control of the shape of
a plane lattice, since its covolume alone bounds the product of
the two successive minima. We also need the plane to pass through
a region where there is room for the steps. We obtain these
properties simultaneously for many translated arrays.

\subsection{The two multiplicities}

Fix integers $d\ge2$ and $1\le k<d$. Write $G=[n]^d$ and let
$X\subseteq G$ be nonempty. A $k$-flat is a real affine subspace
of dimension $k$. Let $S\subseteq X$ be the selection. In the
\emph{ordinary} problem a witnessing flat contains $k+1$
affinely independent points of $S$. In the \emph{grid} problem
with parameter $2\le r\le n$, a witnessing flat contains
\begin{equation}\label{grid}
 \left\{b+\sum_{i=1}^k j_i v_i: 0\le j_i<r,\ j_i\in\Z\right\}
 \ \subseteq S
\end{equation}
for independent $v_1,\ldots,v_k$. The base point and all steps
are integral since $r\ge2$. No orthogonality is required.

For $t\ge1$ an integer, a target $Q\in X$ is covered if $Q\in S$
or if at least $t$ distinct witnessing flats contain $Q$. The
intersection of a witnessing flat with $S$ can contain many copies
of \eqref{grid}. It counts only once at $Q$. Two distinct flats
through $Q$ necessarily have distinct directions.

Write $M_\theta(X;r,t)$ for the minimum size of $S$ covering
at least $\theta |X|$ points in the grid problem, $0<\theta\le1$.
Use $M_\theta^{\rm ord}(X;t)$ for the ordinary problem. The
dimension $k$ is understood. The convention about $Q\in S$ gives
both quantities the upper bound $|X|$ at any multiplicity. In the
ordinary case we use $r=2$ in bounds up to constants. This is a
convention on scales only. A triangle need not contain the four
vertices of a nondegenerate parallelogram.

\subsection{Scales and main results}

Put
\begin{equation}\label{scales}
 D=d+dk-k,\qquad \alpha=\frac{d}{D},\qquad x=\frac nr,
 \qquad Y=\frac{x^{dk}}{t}.
\end{equation}
We use the quantities
\begin{align}
 W&=n^d Y^{-\alpha}
   =n^{d(d-k)/D}r^{kd^2/D}t^{d/D},\label{W}\\
 W_*&=\min(n^d,W),\qquad L=1+\log^+ Y,\label{Wstar}
\end{align}
where $\log^+y=\max(0,\log y)$. Constants in bounds can always
depend on $d,k$. Other dependencies will be indicated, especially
when $r$ or $t$ might grow with $n$.

\begin{theorem}[Fixed-fraction coverage]\label{main}
Let $0<\theta<1$ be fixed. Uniformly in $n,r,t$,
\begin{equation}\label{fraction}
 M_\theta(G;r,t)\asymp_{d,\theta} W_* .
\end{equation}
The same estimate holds with $X$ in place of $G$ if $X$ contains
all integer points in a Euclidean ball of radius $\rho n$ contained
in $[1,n]^d$, where $\rho>0$ is fixed. In this case the constants
can depend on $\rho$. For the ordinary problem the estimate holds
with $r=2$.
\end{theorem}

\begin{theorem}[Full coverage]\label{full}
For $X$ satisfying the ball hypothesis of Theorem~\ref{main},
\begin{equation}\label{fullbound}
 W_*\ll_{d,\rho} M_1(X;r,t)
 \ll_{d,\rho}\min\{n^d, W L^{1-\alpha}\max(1,L/t)^\alpha\}.
\end{equation}
The same bounds hold in the ordinary problem with $r=2$.
For $Y$ above a constant depending only on $d,\rho$, the selection
in the upper bound can be made entirely in the given ball, with
$t$ witnessing flats even at selected points.
\end{theorem}

In particular the loss in \eqref{fullbound} is at most $L$ in the
range $Y\ge1$. When $t\ge L$ it is at most $L^{1-\alpha}$.
The reduction in the power of $L$ comes from dividing the required
multiplicity among cheaper arrays and controlling repetitions of
the same direction.

\begin{theorem}[Dense subsets]\label{dense}
Fix $0<\theta<1$, $\delta>0$ and $r\ge2$. If $X\subseteq G$ has
size at least $\delta n^d$, then
\[
 M_\theta(X;r,t)\asymp_{d,\theta,\delta,r} W_*
\]
uniformly in $n,t$. For ordinary spanning the analogous constants
depend only on $d,\theta,\delta$.
\end{theorem}

The choice of the marks from $X$ is essential in this last
assertion. Even a dense set can miss a proposed congruence class
altogether. The proof finds many classes containing suitable
witnesses in many affine sections at the same time. It uses the
multidimensional Szemer\'edi theorem only when a complete grid
is requested. For the ordinary problem, counting points in
lower-dimensional sections suffices.

Theorem~\ref{plane} follows from Theorems~\ref{main} and \ref{full}
by taking $d=3$, $k=2$ and $t=1$ in the ordinary problem. In
these dimensions $D=7$, and the corresponding grid scale is
\[
 W=n^{3/7}r^{18/7}t^{3/7}.
\]
Already for planes the three exponents have different origins.
A height count prices distinct directions, a partition argument
prices the number of points required in each witness, and a
congruence calculation prices the number of directions seen from
a single target.

\subsection{Context and proof strategy}

In the line problem, Erd\H{o}s and Purdy \cite{ep} asked how
economically the square grid could be covered by lines determined
by the selected points. Alon \cite{alon} proved lower and upper
bounds with exponent $d(d-1)/(2d-1)$ in all fixed dimensions, with
a logarithm in the upper bound. Aichholzer, Eppstein and Hainzl
\cite{aeh} studied the planar question under the name geometric
domination, including the version in general position. Ge, Shu and
Xu \cite[Theorem 1.2]{gsx} removed the logarithm in all dimensions
even for coverage by segments. Thus the ordinary one-line case of
our full coverage estimate has a stronger known answer.

The prime arrays and short directions in \cite{ganz} and the
inward directions used by Clawdrave \cite{claw} to improve the
planar constants are relevant to our construction. Section~\ref{lines}
will give a separate proof for lines that allows $r$ consecutive
points of an arithmetic progression and removes the logarithm
for one such line per target. For $r=2$ the result concerns the
same exponent as \cite{gsx}, with no segment requirement. For
$d=2$ the order with $r$ arbitrary and $r$ selected collinear
points was obtained in \cite{ganz}. We include the unstructured
collinear lower bound in all dimensions. We do not assume that
the selected points are in general position.

There are several changes of problem that affect the estimates.

\begin{itemize}
\item Covering by freely chosen linear subspaces, studied in
\cite{bhpt,bcv,stomon}, charges for each subspace. Here an entire
family of affine flats may be spanned by the same small selection.
The cost depends on the overlaps among their generating sets.
\item In point-flat incidence questions one often forbids a
large concentration on subflats. See, for instance,
\cite{beck,brass,lund}. We allow such concentrations in $S$. In
the lower bound we impose a geometric condition \emph{within}
each witness, and prove a count after discarding a single algebraic
hypersurface. The cost of the discard is measured on the target
grid.
\item The two parameters $r$ and $t$ affect different parts of
the proof. For instance, $t$ planes through one target, each
with three marked points, need not give a single plane carrying
a large square array. Conversely, many triangles in one plane
supply no second direction there.
\end{itemize}

The lower bound has an incidence component and an arithmetic
component. Polynomial partitioning \cite{gk,guth,kms} bounds the
number of flats outside a hypersurface on which there is room
for the desired witness. We prove this for separated point sets
in affine coordinates as well as for \eqref{grid}. The relevant
algebraic estimate is a bound on the number of small cubes hit by
a polynomial zero set. It is closely related to neighborhood
estimates of Wongkew, Lotz and Zhang \cite{wong,lotz,zhang}.
We give an elementary proof for the version needed here. The
arithmetic component prices a set of parallel flats by the
covolume of its direction lattice.

For the upper bound consider a nonzero residue $q\in\F_p^d$ and
any integral lift $\widetilde q$. The two lattices
\begin{equation}\label{pair}
 \Z^d\subset \Lambda_q=\Z^d+\Z\,\widetilde q/p
\end{equation}
have index $p$. The first is where the eventual integer steps must
lie. In the second it is easy to find many short frames with a
prescribed approximate orientation. If their span $V$ contains a
nonintegral member of $\Lambda_q$, the section lattices still
have index $p$. What we need is control of the longest step in
$\Z^d\cap V$. A count over all $q$ makes it possible to discard
the exceptional shapes, then return to an individual $q$.

The count for a typical $q$ is two-sided, and its selected
incidences are unchanged under scalar multiplication of $q$.
These properties are needed for the dense-set theorem. In that
argument we fix the direction $V$ first and count differences
between residue classes in a dense section. The resulting
incidences must be converted back into a positive fraction of
successful targets. An average over $V$ alone would not rule out
concentration on a small set of targets and translations.

We use $A\ll B$ and $B\gg A$ to mean $A\le CB$, and $A\asymp B$
for both estimates. The constants can change from line to line.
All norms on Euclidean spaces in the proof are Euclidean unless
otherwise specified. Our arguments count ordered frames, without
identifying permutations or changes of lattice basis.

\tableofcontents

\section{Lattice sections and their heights}\label{lattices}

We record quantitative facts about lattices with special attention
to which lattice is being measured. A lattice $M$ of rank $j$
is always given its covolume $\det M$ in its real span. Its
successive minima $\lambda_i(M)$ are the least radii such that
the closed ball about the origin contains $i$ independent members
of $M$. They are attained. We can choose independent
$u_1,\ldots,u_j$ with $\norm{u_i}=\lambda_i(M)$ by adjoining a
shortest vector outside the span of the preceding ones at each
step. Indeed among any $i$ independent vectors at least one lies
outside that span. This choice yields a frame and need not yield
a lattice basis.

\subsection{Two elementary volume arguments}

We will use only the following constant-factor form of Minkowski's
second theorem \cite{cassels}. A proof for balls recalls why the
constants can be uniform under very anisotropic changes of the
lattice.

\begin{lemma}\label{minima}
For every rank $j$ lattice $M$,
\[
 \det M\ \le\ \prod_{i=1}^j\lambda_i(M)
     \ \le\ \frac{2^j}{\omega_j}\det M ,
\]
where $\omega_j$ is the volume of the unit $j$-ball. Also every
point in the span of $M$ is within $j\lambda_j(M)/2$ of $M$.
\end{lemma}
\begin{proof}
The parallelotope generated by the selected $u_i$ has volume an
integer multiple of $\det M$, and at most the product of their
lengths. Choose orthonormal coordinates adapted to the flag
$\Span(u_1,\ldots,u_i)$. Let $A$ divide the $i$th coordinate by
$\lambda_i(M)$. A nonzero lattice point whose last nonzero
coordinate has index $i$ has norm at least $\lambda_i(M)$ by
the greedy choice. Its image under $A$ has norm at least one.

The open balls of radius $1/2$ about $AM$ therefore have disjoint
interiors. Their density cannot exceed one, as is seen by
integrating their indicator sum over a fundamental parallelotope
of $AM$. Hence
\[
 \omega_j2^{-j}\le\det(AM)
     =\frac{\det M}{\prod_i\lambda_i(M)}.
\]
For the covering assertion write the specified point as a linear
combination of the $u_i$ and round each coefficient to the nearest
integer. The sum of the rounding errors in norm is at most
$\sum_i\norm{u_i}/2$.
\end{proof}

We will use volume estimates for a lattice with an arbitrary
shift in its span. For any such shift $b$ and any ball $B(z,R)$
in this span, writing $R_0=j\lambda_j(M)/2$, we have
\begin{equation}\label{vor}
 \frac{\omega_j (R-R_0)_+^j}{\det M}
 \le \#((b+M)\cap B(z,R))
 \le \frac{\omega_j(R+R_0)^j}{\det M}.
\end{equation}
Here $a_+=\max(a,0)$. To verify \eqref{vor}, associate to each
point of $b+M$ the points for which it is a nearest lattice
point. Ties lie in countably many hyperplanes and have measure
zero. These cells tile up to null sets by translations, have
volume $\det M$ by integration over a fundamental parallelotope,
and lie in balls of radius $R_0$. The cells of the counted points
cover the smaller ball up to null sets and lie in the larger one.

\subsection{Rational subspaces}

Let $\mathcal L$ be a full rank lattice in $\R^d$. Call a linear
$k$-space $V$ rational for $\mathcal L$ if $\mathcal L\cap V$ has
rank $k$. Put
\[
 h_{\mathcal L}(V)=\det(\mathcal L\cap V).
\]
For $\mathcal L=\Z^d$ write $\Gamma_V=\Z^d\cap V$ and
$h(V)=\det\Gamma_V$. In this case $h(V)\ge1$, since the square
of the volume of an integer frame is the sum of squares of its
maximal minors. Also $\Gamma_V$ is primitive. If an integer
multiple of a vector in $\Z^d$ belongs to $\Gamma_V$ and the
multiplier is nonzero, the vector itself lies in $V$. In
particular for every prime $p$ the image
\begin{equation}\label{Vp}
 V_p=\{\bar v: v\in\Gamma_V\}\subseteq\F_p^d
\end{equation}
has dimension exactly $k$, since the kernel of reduction on
$\Gamma_V$ is $p\Gamma_V$. A bar denotes reduction modulo $p$.

For a primitive integer normal $\nu\in\Z^d$ we have
$h(\nu^\perp)=\norm\nu$. Indeed the map $z\mapsto\langle\nu,z\rangle$
on $\Z^d$ has image $\Z$. Append to a basis of the kernel an
integer vector mapped to one. The resulting determinant has
absolute value one, and the last vector has distance $1/\norm\nu$
from the kernel. This recovers the height in the heuristic for
planes in the introduction.

\begin{lemma}[Population of a spanned flat]\label{population}
If a $k$-flat $F$ with direction $V$ contains $k+1$ affinely
independent points of $G$, then $V$ is rational and
\[
 |F\cap G|\ll_d n^k/h(V).
\]
\end{lemma}
\begin{proof}
Taking differences from one of the points supplies $k$ independent
vectors of $\Gamma_V$ of length at most $\sqrt d\,n$. Thus the
last minimum is at most $\sqrt d\,n$. The points of $F\cap\Z^d$
form a translate of $\Gamma_V$ and $F\cap G$ lies in a ball of
radius $\sqrt d\,n$ in $F$. Apply the upper estimate in
\eqref{vor}.
\end{proof}

A large determinant does not in general force a small population
in a bounded region without a spanning hypothesis. For example
in dimension three take the plane spanned by $(1,0,0)$ and
$(0,1,m)$. The integral section has covolume $\sqrt{1+m^2}$.
In a cube much smaller than $m$, a translate containing a long
row parallel to the first axis can have many points while
$n^2/h(V)$ tends to zero for fixed $n$ and $m\to\infty$. The
same example illustrates the issue with the largest minimum in
the opposite direction of the proof.

\subsection{Parallel sections at controlled height}\label{parallels}

Here is a complementary estimate that counts all the occupied
parallel flats in a direction. It uses a modest bound on the
largest minimum.
\begin{lemma}\label{parallelnumber}
If $\lambda_k(\Gamma_V)\le Bn$, the number of translates of $V$
meeting $G$ is at most $C_{d,B} n^{d-k}h(V)$.
\end{lemma}
\begin{proof}
For each translate choose a point $z_F\in G$ on it. In the same
flat the points $z_F+v$ with $v\in\Gamma_V$ and
$\norm v\le(1+kB)n$ all lie in an enlarged cube of side
$O_{d,B}(n)$. By the lower estimate in \eqref{vor} each flat
contributes at least $c_{d,B} n^k/h(V)$ such points. The sets
from different flats are disjoint. Division into the number of
integer points of the enlarged cube proves the claim.
\end{proof}

\section{Counting directions, including the exceptional shapes}
\label{heights}

Height-asymptotic formulas for rational Grassmannians go back to
Schmidt \cite{schmidt}. See Kim \cite{kim} for a refinement with
a varying height and Horesh and Karasik \cite{hk} for simultaneous
counting with restrictions on directions and lattice shapes.
Related distribution problems with arithmetic restrictions appear
in \cite{amw}. We need only upper bounds. The proof below also
works for a varying ambient lattice with a shortest-vector lower
bound. In the construction this lattice will vary with the target
residue and the prime.

\begin{lemma}[Direction count]\label{dircount}
Suppose $\lambda_1(\mathcal L)\ge b>0$. For $H>0$ the number
of rational $k$-spaces for $\mathcal L$ with
$h_{\mathcal L}(V)\le H$ is at most $C_{d,b} H^d$. Among these,
for $A\ge1$ the number satisfying
\begin{equation}\label{badshape}
 \lambda_k(\mathcal L\cap V)>A H^{1/k}
\end{equation}
is at most $C_{d,b}A^{-1/2}H^d$.
\end{lemma}
\begin{proof}
Scaling by $1/b$ reduces to $b=1$, replacing $H$ by $b^{-k}H$
and leaving $A$ fixed. Assume this normalization. Stratify the
spaces by their minima, writing
\[
 2^{m_i}\le \lambda_i(\mathcal L\cap V)<2^{m_i+1},\qquad
 0\le m_1\le\cdots\le m_k,
\]
and set $B_i=2^{m_i}$. Choose one independent frame
$u_1,\ldots,u_k$ with $\norm{u_i}<2B_i$ in each space. The
ordered frames
\begin{equation}\label{shears}
 u_i'=u_i+\sum_{j<i} a_{ij}u_j,\qquad
 0\le a_{ij}\le\fl{B_i/B_j},\quad a_{ij}\in\Z
\end{equation}
are all distinct. The vectors on the right are the original
$u_j$. This ensures $\norm{u_i'}\le2kB_i$ even if some gaps in
the scale are large.

Each such frame determines $V$ uniquely. The number of choices
for $u_i'$ from $\mathcal L$ in this ball is $O_d(B_i^d)$ by
packing balls of radius $1/2$. On the other hand every $V$
supplies at least $\prod_{j<i}(B_i/B_j)$ frames, with the product
over all pairs $j<i$. Set
\[
 m=\sum_i m_i,\qquad g_i=m_{i+1}-m_i\quad (1\le i<k).
\]
Counting all frames and dividing gives the bound
\begin{equation}\label{shearbound}
 C_d\,2^{dm}\,2^{-\sum_{i=1}^{k-1}i(k-i)g_i}
\end{equation}
on the stratum. Indeed the $i$th gap appears once for every pair
of indices straddling it.

By Lemma~\ref{minima}, $2^m\le C_d H$. For fixed gaps, $m$ is
an affine function of $m_1$ with positive integer slope $k$.
Summation over allowed $m_1$ costs $O_d(H^d)$ in the first factor
of \eqref{shearbound}. The other factor has convergent sum over
the nonnegative gaps. This proves the first assertion.

For the second, $2^{m_1}\le (C_d H)^{1/k}$, and \eqref{badshape}
therefore implies
\[
 2^{\sum_i g_i}=2^{m_k-m_1}>c_d A .
\]
For $k\ge2$ retain half of the decay of the gap factor for a
convergent series and use the remaining half to gain $O_d(A^{-1/2})$.
For $k=1$ the only minimum is the covolume, so the exceptional set
is empty.
\end{proof}

\begin{corollary}\label{weighted}
For ordinary rational directions,
\[
 \sum_{h(V)\le H}\frac{1}{h(V)}\ll_d H^{d-1}.
\]
The same bound with a factor $O_d(A^{-1/2})$ holds if one sums
only over $\lambda_k(\Gamma_V)>A H^{1/k}$.
\end{corollary}
\begin{proof}
Decompose into $2^{-j-1}H<h(V)\le2^{-j}H$ for $j\ge0$. On
each range apply Lemma~\ref{dircount} with height cut $2^{-j}H$.
The minimum threshold in the exceptional sum is at least
$A(2^{-j}H)^{1/k}$. Sum the geometric series with ratio
$2^{-(d-1)}$.
\end{proof}

\subsection{How many frames can the short directions absorb?}

We will use a second consequence of the count. This time the
weight comes from the number of frames in a space. The ambient
lattice may vary.

\begin{lemma}\label{smallheight}
Suppose $\lambda_1(\mathcal L)\ge b>0$. Among ordered independent
$k$-tuples in $\mathcal L$ of vectors of norm at most $R$, the
number spanning a space of height at most $\xi R^k$ for
$\mathcal L$ is
\[
 O_{d,b}\big(\xi^{d-k} R^{dk}\big),\qquad 0<\xi\le1 .
\]
\end{lemma}
\begin{proof}
If $V$ occurs, $\lambda_k(\mathcal L\cap V)\le R$. By
\eqref{vor} there are at most $C_d R^k/h_{\mathcal L}(V)$
possible vectors in $V$. Thus spaces with height in $(J/2,J]$
contribute in total at most
\[
 C_{d,b}J^d(R^k/J)^k
    = C_{d,b}R^{k^2}J^{d-k}.
\]
Sum at $J=2^{-j}\xi R^k$. The strict inequality $k<d$ makes
this summable and gives the displayed bound.
\end{proof}

There is a useful contrast between these weighted sums. For
incidences on a target grid the weight is a single inverse power
of the height, so $d>1$ suffices for summability. For the upper
construction we count $k$ independent vectors in a section.
The inverse $k$th power occurs, and the codimension $d-k$ is
exactly the saving that prevents low-dimensional choices of
direction from exhausting the available frames.

\section{How many witnessing flats can a selection span?}
\label{partition}

Here the principal issue is the factor $r^{k(d+1)}$ in the
denominator of the flat count. The direct count by spanning
tuples would give only $O(s^{k+1})$, where $s=|S|$. Even division
by the number of independent tuples available in each witness
would generally be inadequate. The extra saving comes by requiring
the whole tuple to be local with respect to a partition of the
ambient space.

\subsection{The polynomial facts}

For clarity we record the partition statement and its short proof.
It is the point form of the Guth--Katz polynomial partition
theorem \cite[Theorem 4.1]{gk}, also stated in \cite{guthv}.
The use of a product keeps track of connectedness in the
complement, without any need to count its connected components.

\begin{lemma}\label{pp}
If $S$ is a set of $s$ points of $\R^d$ and $l\ge1$ is an integer,
there is a nonzero real polynomial $P$ of degree at most $l$
such that every connected component of $\R^d\setminus Z(P)$
contains at most $C_d s/l^d$ points of $S$.
\end{lemma}
\begin{proof}
Given $m\ge1$ finite sets, choose a space of real polynomials of
dimension $m+1$ in degree at most $C_d m^{1/d}$. This is possible
by the monomial count. On the unit coefficient sphere consider,
for each set $A$, the function of the polynomial $f$ given by
\[
 \sum_{a\in A}\max\{-1,\min\{1,f(a)/\varepsilon\}\}.
\]
These $m$ functions give an odd continuous map from the $m$-sphere
to $\R^m$. By Borsuk--Ulam \cite{matousek} it has a zero.
Let $\varepsilon$ decrease to zero and take a convergent
subsequence of the unit coefficient vectors. The limiting
polynomial is nonzero and has at most $\abs A/2$ points of $A$
on each strict sign side. For example each strictly positive
limiting value eventually contributes one, and each other value
contributes at least minus one.

Bisect the strict sign classes successively, starting with $S$.
At stage $i$ there are at most $2^i$ classes to bisect, so the
product of the first $j$ polynomials has degree at most
$C'_d 2^{j/d}$. Its complement has fixed signs on every component,
and a strict sign class contains at most $s/2^j$ points. Taking
the largest $j$ allowed by $C'_d2^{j/d}\le l$ proves the estimate.
For bounded smaller $l$ take $P=1$ and enlarge $C_d$.
\end{proof}

We use the product-set zero bound, often called the
Schwartz--Zippel bound \cite{schwartz,zippel}. A nonzero
polynomial of degree at most $l$ in $j$ variables has at most
$l a^{j-1}$ zeros on a product of $j$ sets of size $a$.
For a quick proof let $i$ be the degree in the last variable.
The leading coefficient has degree at most $l-i$. By induction
it vanishes on at most $(l-i)a^{j-2}$ base points. Above all
remaining base points there are at most $i$ zeros per fiber.
The one-variable case starts the induction.

\subsection{The grid count by edges}

Suppose first that $P$ is as in Lemma~\ref{pp}, and that
$1\le l\le c_d r$. Take any witnessing flat $F$ in the grid
problem with $F\not\subseteq Z(P)$, and choose one witness
\eqref{grid}. In its affine coordinates $P$ restricts to a
nonzero polynomial $f$ in $k$ variables of degree at most $l$.

For a given axis, among the $r^{k-1}$ lines of the witness
parallel to it at most $l r^{k-2}$ have $f$ identically zero
when $k\ge2$. Indeed choose one nonzero coefficient in the
expansion in the axial variable and use the product-set bound.
For $k=1$ no line is exceptional. An exceptional line has at
most $r-1$ unit edges. On any other line each of at most $l$
roots meets at most two closed unit edges. Thus at most
\[
 3k l r^{k-1}
\]
edges over all axes meet $Z(f)$.

At each of the $(r-1)^k$ possible initial vertices take the
tuple consisting of that vertex and its $k$ forward neighbors.
An edge belongs to at most one such star, because its starting
vertex is prescribed. If $3k c_d<2^{-k-1}$, at least
$2^{-k-1}r^k$ stars avoid the zero set entirely. In the ambient
space each such star is connected off $Z(P)$ and its ordered
vertices are affinely independent. In particular the vertices
lie in the same ambient component. Checking nonvanishing at the
vertices alone would not give this conclusion.

If $s_i$ denotes the selected population of an ambient component,
the total number of available ordered tuples in common components
is at most
\begin{equation}\label{tuple}
 \sum_i s_i^{k+1}
   \le s \left(C_d s/l^d\right)^k.
\end{equation}
Here only components with a selected point need be included.
An independent tuple cannot witness two distinct flats. Taking
$l=\fl{c r}$, for a sufficiently small fixed $c>0$ and $r$ large
enough, proves the bound
\begin{equation}\label{flatcount}
 \#\{F\mid F\text{ witnesses},\ F\not\subseteq Z(P)\}
 \ll_{d,c} \frac{s^{k+1}}{r^{k(d+1)}}.
\end{equation}
For bounded $r$ take $P=1$ and use the direct tuple count. This
also proves \eqref{flatcount} for ordinary spanning with $r=2$.

\subsection{Separated witnesses and grids with holes}

A complete grid gives a particularly short proof, but the
separation of its points after an affine change of coordinates
is enough. This provides a more flexible lower bound, useful
when one knows only the density of a set of selected points
on a large progression.

\begin{definition}\label{separated}
Fix $\beta,\sigma>0$. A separated witness at scale $r$ in a
$k$-flat $F$ consists of at least $\beta r^k$ selected points
spanning $F$, whose images under some affine isomorphism from
$F$ to $\R^k$ lie in $[0,1]^k$ at pairwise distances at least
$\sigma/r$.
\end{definition}

The affine coordinate system may vary with $F$. For example,
any spanning subset of relative density at least $\beta$ of
\eqref{grid} is a separated witness with $\sigma=1$, by scaling
its index coordinates. For large enough $r$ depending on
$\beta$, every such subset spans. This follows since a proper
hyperplane in the index coordinates contains at most $r^{k-1}$
grid points. This observation explains the relevance of affine
normalization even when the original flat lies in a very thin
part of the cube.

Here is the polynomial zero estimate for this application. In
the following lemma the small cubes include their boundaries.

\begin{lemma}\label{cube}
Partition the unit $j$-cube into $m^j$ congruent coordinate
cubes by equal subdivisions of each coordinate. If $f$ is a
nonzero real polynomial of degree at most $l$, $1\le l\le m$,
its zero set meets at most $C_j l m^{j-1}$ small cubes.
\end{lemma}
\begin{proof}
For $j=1$ count the at most two intervals per root. For $j>1$
first count small cubes having a zero on their boundary. In a
fixed coordinate direction there are $m+1$ slicing hyperplanes.
At most $l$ have $f$ identically zero, since the corresponding
distinct linear factors divide $f$. On those slices we count
all $m^{j-1}$ faces. On the other slices the inductive bound
gives at most $C_{j-1} l m^{j-2}$ faces per slice. Each face
is adjacent to at most two cubes. Summing over directions gives
the required bound for boundary zeros.

For each remaining small cube counted by the lemma, $f^2$ is
strictly positive on the boundary and vanishes at an interior
point. A single sufficiently small $\varepsilon>0$ ensures that
the minimum of
\[
 g(x)=f(x)^2+\varepsilon\sum_{i=1}^j x_i^{2l+2}
\]
on each such cube is attained in its interior. This is possible
by compactness of each boundary and finiteness of the cubes.
These minima give distinct common real zeros of the $j$ partial
derivatives of $g$.

To bound their number, the equation $\partial_i g=0$ expresses
$x_i^{2l+1}$ as a polynomial of total degree at most $2l-1$.
At common zeros every polynomial can therefore be reduced to a
linear combination of the monomials with all exponents at most
$2l$. The reduction terminates because each replacement lowers
total degree. On any finite set of $N$ distinct common zeros,
polynomial evaluation is onto $\R^N$. Indeed a linear function
separating the points exists by avoiding finitely many proper
hyperplanes, and one can interpolate in that function. Hence
$N\le(2l+1)^j$. Since $l\le m$, this is $O_j(l m^{j-1})$.
\end{proof}

The proof counts interior critical points after a perturbation
of a square. In particular it does not require a smooth zero
set or a generic coordinate chart.

\begin{lemma}\label{separatedpartition}
The estimate \eqref{flatcount} holds for separated witnesses
with constants allowed to depend on $\beta,\sigma$. The constant
$c$ in $l=\fl{cr}$ can be made arbitrarily small depending on
these data and $d$. Moreover, if a polynomial of degree at most
$l$ vanishes on all the selected points of such a witness, then
it vanishes on the entire flat.
\end{lemma}
\begin{proof}
Take the affine coordinates of Definition~\ref{separated}. Let
$B$ be a sufficiently large constant, chosen before $c$, and
put $m=\fl{r/B}$. For $r\ge2B$ every small cube in the
$m$-subdivision has side between $B/r$ and $2B/r$.
Assign each point on a common face to just one cube.

Packing disjoint balls in $\R^k$ shows that the assigned
population in any one cube is $O_{k,\sigma}(B^k)$ for $B\ge1$.
If that population is contained in a proper affine hyperplane,
packing in the hyperplane gives $O_{k,\sigma}(B^{k-1})$. The
bound holds also for $k=1$, when a proper affine hyperplane is
a point. Summing the latter estimate over all cubes gives
$O_{k,\sigma}(r^k/B)$ points in cubes failing to span. Choose
$B$ so that this is at most $\beta r^k/4$.

If the polynomial restricts to a nonzero polynomial, take
$c$ small enough that $l\le m$. By Lemma~\ref{cube}, the cubes
meeting the zero set in these coordinates support in total at
most
\[
 O_{k,\sigma}(B^k l m^{k-1})
    = O_{k,\sigma}(c B r^k)
\]
points. Choose $c$ still smaller to make this at most
$\beta r^k/4$. Thus at least $\beta r^k/2$ points are in cubes
which span and avoid the zero set. This proves the asserted
vanishing implication. Since each cube has bounded population,
there are $\gg_{d,\beta,\sigma} r^k$ such cubes.

For the partition polynomial choose one ordered independent
tuple from each of those cubes. It lies in a single ambient
component since the cube is connected and its inverse affine
image avoids the zero set. The assignment convention ensures
distinct tuples. Now \eqref{tuple} proves the flat count.
For $r$ below the fixed threshold required for this argument
use $P=1$ for the count. The vanishing assertion can be ensured
there by reducing $c$ so the degree under consideration is zero
for $r<2B$. If $l=0$ at any other value of $r$, that assertion
is again immediate and the direct tuple count applies with a
constant depending on $c$.
\end{proof}

\subsection{A different witness on a line}

When $k=1$ we may weaken the condition all the way to any $r$
distinct selected points. No spacing assumption, even after a
change of scale, is needed. Indeed a line outside $Z(P)$ has at
most $l$ points in it. The remaining points of a witness belong
to at most $l+1$ open intervals of the line. Consecutive selected
points within the intervals give at least
\[
 (r-l)-(l+1)
\]
pairs in common ambient components. If $l\le r/4$ and $r\ge4$
this is at least $r/4$. For bounded $r$ use the ordinary pair
count. Thus \eqref{flatcount} holds in this version as well.
The vanishing implication follows directly from the univariate
root bound.

This line argument is consistent with classical rich-line
estimates from the Szemer\'edi--Trotter theorem \cite{st} in
dimension two. In higher dimensions a large coplanar family of
lines can prevent the same gain in $r$ with the ambient dimension
in the exponent. The allowance for the single hypersurface in
\eqref{flatcount} is the mechanism that avoids this issue here.

\section{The incidence lower bound}\label{lower}

We assemble the lower estimate in a form that includes the
weaker witness assumptions. For each of them all witnessing
flats are spanned, and each requires at least $c_0 r^k$ points
for a positive constant $c_0$ independent of $n,r,t$. For
ordinary spanning we use $r=2$.

\begin{theorem}\label{incidence}
Suppose that $S\subseteq G$ covers at least $\tau n^d$ targets
of $G$, $0<\tau\le1$, with $t$ distinct flats required off $S$.
Then
\[
 |S|\gg_{d,\tau} W_*
\]
in the grid and ordinary versions. The same lower bound holds
for separated witnesses with constants depending also on
$\beta,\sigma$, and for arbitrary $r$ selected points per line
when $k=1$.
\end{theorem}
\begin{proof}
Set $s=|S|$. We may assume $s<\tau n^d/4$, since otherwise
the conclusion follows from $W_*\le n^d$. Take $c$ in the
preceding section small enough also to satisfy $c\le\tau/4$.
With $l=\fl{cr}$, take the partition polynomial used for
\eqref{flatcount}, or $1$ in the bounded range. Its zero set
contains at most $l n^{d-1}\le\tau n^d/4$ points of $G$.

We will use the auxiliary estimate
\begin{equation}\label{monomial}
 s\gg r^d .
\end{equation}
If $s<\binom{l+d}{d}$, linear algebra gives a nonzero polynomial
of degree at most $l$ vanishing on $S$. In the grid case the
product-set bound in the coordinates of \eqref{grid} forces
vanishing on every witnessing flat because $l<r$. For the
other cases use Lemma~\ref{separatedpartition} or the line
argument, taking $l=0$ in the ordinary case. The polynomial
would then vanish on all covered targets, impossible by the
product-set bound on $G$. This proves \eqref{monomial} for
large $r$, and $s\ge1$ suffices for bounded $r$.

At least $\tau n^d/2$ of the covered targets lie outside both
$S$ and $Z(P)$. Choose exactly $t$ witnessing flats for each.
Every chosen flat lies outside the family contained in $Z(P)$.
We count incidences between those targets and their chosen
flats. In the upper estimate we can use the entire population
of each flat in $G$.

In a single direction, distinct parallel flats are disjoint.
Thus at most $s/(c_0 r^k)$ of them are available. For the
directions of height at most $H$ use this estimate,
Lemma~\ref{population} and Corollary~\ref{weighted}. For the
remaining directions use \eqref{flatcount} and the individual
bound $C_d n^k/H$. Division by $n^k$ gives
\begin{equation}\label{split}
 t n^{d-k}
   \ll \frac{s}{r^k}H^{d-1}
       +\frac{s^{k+1}}{r^{k(d+1)}H}.
\end{equation}
The inequalities are valid for every $H>0$. In particular they
remain valid when $H<1$ since the first range is then empty.

The two expressions on the right agree at
\begin{equation}\label{critical}
 H_0=s^{k/d}/r^k .
\end{equation}
By \eqref{monomial} this height is bounded below by a positive
constant. Substitution gives
\[
 t n^{d-k}\ll s^{1+k-k/d}r^{-kd}
               =s^{D/d} r^{-kd}.
\]
Solving for $s$ gives $s\gg W$ under our assumption on $s$.
Combining the two cases proves the theorem.
\end{proof}

As a consequence Theorems~\ref{main}, \ref{full} and \ref{dense}
all have their claimed lower bounds. A set containing the
integer points of the prescribed ball has cardinality
$\gg_{d,\rho} n^d$ for $n$ large by inscribing a cube. For
bounded $n$ we use the standing assumption that $X$ is nonempty
and enlarge constants.

\section{Where efficient witnesses occur}\label{structure}

The height split gives information on families of witnesses at
the sharp scale. This also specifies how much is lost if one
insists on especially thin or especially crowded flats. We use
the grid convention in this section. All assertions continue
to hold with the other witness conventions in
Theorem~\ref{incidence}, with the same additional dependencies
of constants.

Let $S$ cover at least $\tau n^d$ points with
\begin{equation}\label{efficient}
 s=|S|\le C_0 W,\qquad s<\tau n^d/4,
\end{equation}
and choose the polynomial and the incidences in the proof of
Theorem~\ref{incidence}. Denote that incidence set by
$\mathcal I$. Thus
\[
 (\tau/2)t n^d\le|\mathcal I|\le t n^d.
\]
For a flat $F$ let $m(F)$ be the number of its incidences in
$\mathcal I$. Its selected population will be denoted by $s(F)$.
These two quantities concern different sets of points. In
particular $m(F)$ can be much larger than $s(F)$.

\begin{proposition}\label{structurethm}
Under \eqref{efficient}, given any $\varepsilon>0$ one may
discard at most $\varepsilon t n^d$ incidences so that every
remaining incidence lies on a flat $F$ with direction $V$
satisfying
\begin{align}
 h(V)&\asymp H_0,\qquad
 \lambda_i(\Gamma_V)\asymp H_0^{1/k}\quad(1\le i\le k),
 \label{structured1}\\
 s(F)&\asymp r^k,\qquad
 m(F)\asymp n^k/H_0 .\label{structured2}
\end{align}
Here $m(F)$ refers to the original chosen incidences. The constants
may depend on $C_0,\tau,\varepsilon$. For $\varepsilon<\tau/4$
there are $\gg H_0^d$ directions each supporting
$\gg s/r^k$ flats satisfying \eqref{structured1}--\eqref{structured2}.
\end{proposition}
\begin{proof}
Set
\[
 J=n^k\frac{s}{r^k}H_0^{d-1}
   =\frac{n^k s^{k+1}}{r^{k(d+1)}H_0}.
\]
Since $W^{D/d}=t n^{d-k}r^{kd}$, we have $J\asymp t n^d$
by \eqref{efficient} and the last estimate in the proof of
Theorem~\ref{incidence}. The part
of the first term of \eqref{split} below $a H_0$ bounds its
incidence count by $O(a^{d-1}J)$. The second term above $bH_0$
gives $O(J/b)$. Choose $a$ small and $b$ large so these losses
together are less than $\varepsilon t n^d/3$.

Inside this range discard the directions with
$\lambda_k(\Gamma_V)>A(bH_0)^{1/k}$. The second assertion of
Corollary~\ref{weighted} bounds the loss by
$O(A^{-1/2}b^{d-1}J)$. Take $A$ sufficiently large. Since
$h(V)\ge aH_0$, the inequality
$h(V)\le\prod_i\lambda_i(\Gamma_V)$ then gives the lower bound
for every minimum in \eqref{structured1}. Both conditions in
\eqref{structured1} hold at a total further loss below
$\varepsilon t n^d/3$.

For each direction at most $s/(B r^k)$ parallel flats have
$s(F)>B r^k$. Hence these account for $O(b^{d-1}J/B)$
incidences within the height range. There are
$O(s^{k+1}/r^{k(d+1)})$ counted flats in total. Those with
$m(F)<\nu n^k/H_0$ therefore account for $O(\nu J)$
incidences. Choosing $B$ large and $\nu$ small uses at most
the remaining third of the allowed loss. The other inequalities
in \eqref{structured2} follow from the witness size and
Lemma~\ref{population}.

Finally the retained flats number at least a constant times
\[
 t n^d H_0/n^k\asymp (s/r^k)H_0^d.
\]
There are $O(H_0^d)$ possible directions in the height range,
and each has at most $s/(c_0r^k)$ counted flats. Discarding
directions with fewer than a sufficiently small constant times
$s/r^k$ counted flats leaves at least half of the above lower
bound. Dividing by the per-direction upper bound proves the
last assertion.
\end{proof}

For the plane problem with $r$ bounded and $t=1$,
\eqref{structured1} says that the important normals have length
of order $n^{2/7}$ and that the two plane minima are of order
$n^{1/7}$. Each of order $n^{6/7}$ directions must support of
order $n^{3/7}$ planes in the sense of the last assertion.
The corresponding numbers of targets and marks on these planes
are of orders $n^{12/7}$ and $1$. Thus a proof of sharpness
using a small set of exceptionally crowded planes would have
to overcome a direct incidence obstruction.

\subsection{Restrictions on allowed directions}

One can state a useful version without assuming efficiency of
the selection. Let $\mathcal V$ be any family of rational
$k$-spaces and restrict attention to flats with direction in
$\mathcal V$. Suppose for some $1<\gamma\le d$ and $B\ge1$
that
\[
 \#\{V\in\mathcal V:h(V)\le H\}\le B H^\gamma
 \quad(H\ge1).
\]
The same weighted summation and \eqref{flatcount} give
\begin{equation}\label{restricted}
 t n^{d-k}\ll_{\gamma}
 \frac{B s}{r^k}H^{\gamma-1}
   +\frac{s^{k+1}}{r^{k(d+1)}H}
\end{equation}
when at least $\tau n^d$ targets are covered and
$s<\tau n^d/4$. Constants in this paragraph may depend also
on $\tau$. For $H<1$ the small-height term can again be
retained as a nonnegative overestimate. Optimizing gives
\[
 H=\left(\frac{s^k}{B r^{kd}}\right)^{1/\gamma}.
\]
Consequently the cost under this restriction is at least a
constant times
\begin{equation}\label{sparsescale}
 \min\left\{n^d,
 \left(\frac{t n^{d-k}r^{k(d+1)-kd/\gamma}}
                   {B^{1/\gamma}}\right)^{1/(1+k-k/\gamma)}
      \right\}.
\end{equation}
For example restricting the directions to $k$-spaces in a
fixed coordinate $\gamma$-space with $k<\gamma<d$ satisfies
the hypothesis with a dimensional constant by
Lemma~\ref{dircount}. The change in the exponent of $n$ in
\eqref{sparsescale} then records the cost of losing an ambient
coordinate in the direction choice.

If there are only $N$ allowed directions, a different simple
bound is often convenient. At height at most $N^{1/d}$ apply
Corollary~\ref{weighted}, and above it charge at most
$N^{-1/d}$ per direction. This bounds the total reciprocal
height by $O_d(N^{1-1/d})$ for $N\ge1$. Counting parallel
witnesses as before yields the lower bound
\[
 s\gg \min\{n^d,\ t n^{d-k}r^k N^{-(1-1/d)}\}.
\]
Neither argument assumes that the directions were specified
before the selection. In particular the bounds apply to the
actual direction set of a candidate construction.

\section{Directions through a given residue}\label{residues}

We next prove the main arithmetic result used in the construction.
We require a lower bound uniform in a positive real parameter $T$
that will be comparable to $t^{1/(dk)}$. Keeping the parameter
free is useful when several arrays are used for one target.

For a unit vector $e$ and $0<\eta<1$, call a $k$-space admissible
in orientation if it contains a unit vector at distance at most
$\eta$ from $e$. No orientation of the lattice itself is chosen.
For each prime $p$ put
\begin{equation}\label{heightT}
 H=T^k p^{1-k/d},\qquad U=H^{1/k}
                      =T p^{(d-k)/(dk)}.
\end{equation}
The identity
\begin{equation}\label{incidencescale}
 H^d p^k=T^{dk}p^d
\end{equation}
explains the matching sizes on the two sides of the incidence
relation in the next proposition.

\begin{proposition}[Residue and direction incidences]\label{key}
Fix $\eta$ as above. There are constants
$c,C>0$, $T_0\ge1$, and $p_0\ge2$, depending only on $d,k,\eta$,
with the following property for every prime $p\ge p_0$, every
$T\ge T_0$ and every unit vector $e$. There is a relation
$\mathcal R\subseteq(\F_p^d\setminus\{0\})\times\mathcal V$,
where $\mathcal V$ is the set of rational $k$-spaces, such that
\begin{enumerate}
\item If $(q,V)\in\mathcal R$, then $q\in V_p$, the orientation
of $V$ is admissible, and
\begin{equation}\label{directionscale}
 cH\le h(V)\le CH,\qquad
 cU\le\lambda_1(\Gamma_V)\le\lambda_k(\Gamma_V)\le CU .
\end{equation}
\item The relation is unchanged when $q$ is multiplied by any
nonzero scalar in $\F_p$.
\item Write $\mathcal R(q)=\{V:(q,V)\in\mathcal R\}$ and
$\mathcal R(0)=\varnothing$. For all $q$,
\[
 |\mathcal R(q)|\le C T^{dk},
\]
and for at least half of all $q\in\F_p^d$,
\[
 |\mathcal R(q)|\ge c T^{dk}.
\]
\item For a fixed $q$ and any real line $\ell$ through the
origin,
\begin{equation}\label{linecrowd}
 \#\{V\in\mathcal R(q):\ell\subseteq V\}
       \le C T^{d(k-1)} .
\end{equation}
\end{enumerate}
\end{proposition}

We will prove the statement for all parameter sizes in the indicated
ranges with no comparison between $T$ and $p$. When $t$ is large,
$T$ can exceed $p$. The source of the line-incidence bound
\eqref{linecrowd} is the existence of short spanning vectors in
a second lattice. Short steps in the final lattice alone give a
weaker bound involving powers of $p$.

\subsection{A unimodular lattice for the residue}

For $q\ne0$ let $\Lambda_q$ be as in \eqref{pair} and let
\[
 M_q=p^{1/d}\Lambda_q,\qquad M^{(0)}=p^{1/d}\Z^d.
\]
The lift of $q$ does not matter and multiplication of $q$ by
a nonzero scalar does not change $\Lambda_q$. The quotient
$\Lambda_q/\Z^d$ has order $p$, so $\det M_q=1$ and the index
of $M^{(0)}$ in $M_q$ is $p$.

\begin{lemma}\label{typical}
There is $b=b_d>0$ such that at least $3p^d/4$ residues are
nonzero and satisfy $\lambda_1(M_q)\ge b$ for all sufficiently
large $p$. For these residues $\lambda_d(M_q)\le B_d$ and
the covering radius is bounded by a constant depending only
on $d$.
\end{lemma}
\begin{proof}
If $\lambda_1(M_q)< b$ then there is a nonzero vector
$v\in\Z^d$ with
\[
 \norm v< b p^{1-1/d},\qquad \bar v\in\langle q\rangle.
\]
This follows by multiplying an element of $\Lambda_q$ by $p$.
For $0<b<1$ the length bound forces $\bar v\ne0$, since a
nonzero vector divisible by $p$ has norm at least $p$. A fixed
$v$ allows at most $p-1$ values of $q$. For $p$ large depending
on $b$ the number of such $v$ is at most $C_d b^d p^{d-1}$,
by containment in an integer box. Thus the number of excluded
$q$, including zero, is at most $1+C_d b^d p^d$. Choose $b$
small, then $p$ large. The last assertions follow from
Lemma~\ref{minima} because $\det M_q=1$.
\end{proof}

We call these nonzero residues regular. For each regular $q$
the lattices $M_q$ satisfy the uniform hypotheses of both
Lemmas~\ref{dircount} and \ref{smallheight}. This is why we
work in the rescaled lattice.

\begin{lemma}\label{index}
A space $V$ rational for $\Z^d$ is also rational for $M_q$,
and conversely. If $q\in V_p$ then
\begin{equation}\label{eqheight}
 h_{M_q}(V)=p^{k/d-1}h(V).
\end{equation}
If $q\notin V_p$ the corresponding equation is
$h_{M_q}(V)=p^{k/d}h(V)$. In particular a vector of
$(M_q\cap V)\setminus M^{(0)}$ ensures \eqref{eqheight}.
\end{lemma}
\begin{proof}
Multiplication by a common nonzero scalar preserves the span.
Also $\Z^d\subseteq\Lambda_q\subseteq p^{-1}\Z^d$. These
inclusions give the equivalence of rationality. The map from
$\Lambda_q\cap V$ to $\Lambda_q/\Z^d$ has kernel $\Gamma_V$.
Its image is nontrivial exactly when $q\in V_p$. Indeed, a
nonintegral member, multiplied by $p$, lies in $\Gamma_V$ and
reduces to a nonzero multiple of $q$. Conversely, a member of
$\Gamma_V$ reducing to $q$ can be divided by $p$ to give the
required nonintegral member. The nontrivial image has order
$p$ by primality. The determinant identity follows from the
index and the rescaling on a $k$-space.
\end{proof}

\subsection{Frames in a prescribed orientation}

Fix a regular $q$ and complete $e=e_1$ to an orthonormal
$k$-frame $e_1,\ldots,e_k$. Take
$0<\delta_0<\min(\eta/4,1/(4\sqrt k))$. Consider the product of
balls
\begin{equation}\label{framebox}
 \prod_{i=1}^k B(T e_i,\delta_0 T).
\end{equation}
Every tuple in it is independent. For real scalars $a_i$,
a tuple $w_i$ in the product satisfies
\begin{align*}
 \left\|\sum_i a_i w_i\right\|
 &\ge T\left(\sum_i a_i^2\right)^{1/2}
         -\delta_0 T\sum_i |a_i|\\
 &\ge (1-\delta_0\sqrt k)T\left(\sum_i a_i^2\right)^{1/2}.
\end{align*}
Also $\norm{w_1/\norm{w_1}-e}\le2\delta_0$ by the triangle
inequality. This supplies the desired orientation in the real
span.

Each ball contains at least $c_1 T^d$ vectors of $M_q$ once
$T\ge T_0$, by \eqref{vor} and Lemma~\ref{typical}. The
constant is uniform over centers and regular $q$. In the first
ball we omit $M^{(0)}$. The number omitted is at most
\[
 C_d(1+\delta_0 T p^{-1/d})^d
 \le C'_d (1+\delta_0^d T^d/p).
\]
Taking first $T_0$ and then $p_0$ larger if necessary makes
this at most $c_1 T^d/2$. The estimate works also when the ball
is much larger than the spacing of $M^{(0)}$. We obtain at
least $c_2 T^{dk}$ frames in \eqref{framebox}, each having
first member outside $M^{(0)}$.

All their vectors have length at most $2T$. By
Lemma~\ref{smallheight}, those whose span satisfies
$h_{M_q}(V)<a T^k$ number at most $C a^{d-k}T^{dk}$ for
$0<a<1$. Choose $a$ small enough that this is less than half
of $c_2 T^{dk}$. Every remaining span satisfies
\begin{equation}\label{mheight}
 aT^k\le h_{M_q}(V)\le (2T)^k,\qquad
 \lambda_k(M_q\cap V)\le2T.
\end{equation}
The upper bound for height uses the volume of the frame, which
is an integer multiple of the covolume. By \eqref{vor}, each
such space has only $O_{d,a}(1)$ vectors of its section lattice
of length at most $2T$. It therefore accounts for only boundedly
many of the frames. Thus $\gg T^{dk}$ distinct spaces occur.

\subsection{Passing to the integer section}

For each regular $q$ let $\mathcal R_0(q)$ consist of all
rational spaces with admissible orientation satisfying
\eqref{mheight} and $q\in V_p$. For other residues set it
empty. This relation is invariant under nonzero scalar
multiplication. We have just proved
\[
 c_3 T^{dk}\le|\mathcal R_0(q)|\le C_3 T^{dk}
       \qquad(q\ \text{regular}),
\]
where the upper bound uses Lemma~\ref{dircount} in $M_q$.
Lemma~\ref{index} gives
\begin{equation}\label{heightbefore}
 aH\le h(V)\le 2^k H,\qquad V\in\mathcal R_0(q).
\end{equation}

The short vectors in \eqref{mheight} need not give short vectors
in $\Gamma_V$ after the index change. A naive multiplication
by $p$ on all $k$ vectors would lose powers of $p$. Instead
discard from \emph{all} the sets $\mathcal R_0(q)$ every direction
with
\[
 \lambda_k(\Gamma_V)>A(2^k H)^{1/k}.
\]
By Lemma~\ref{dircount} in $\Z^d$ the number of discarded
directions is at most $C_d A^{-1/2}H^d$. Each belongs to at most
$p^k$ sets, since $q\in V_p$. Thus the total number of pairs lost
is at most
\[
 C_d A^{-1/2}H^d p^k=C_d A^{-1/2}T^{dk}p^d
\]
by \eqref{incidencescale}. For sufficiently large fixed $A$, fewer
than $p^d/4$ residues lose more than $(c_3/2)T^{dk}$ spaces.
At least half of all residues are regular and retain at least
$(c_3/2)T^{dk}$ spaces. Call the resulting relation $\mathcal R$.

The lower bound on $\lambda_1(\Gamma_V)$ in
\eqref{directionscale} now follows from \eqref{heightbefore}
and $h(V)\le\lambda_1(\Gamma_V)\lambda_k(\Gamma_V)^{k-1}$.
To see \eqref{linecrowd}, for a fixed line $\ell\subseteq V$
choose from a short frame in $M_q\cap V$ enough vectors to
extend $\ell$ to $V$. This takes $k-1$ vectors of $M_q$ of
length at most $2T$. There are $O_{d,b}(T^d)$ choices at each
step by the shortest-vector bound and packing. Every choice
determines at most one $V$. The argument includes $k=1$, when
the line itself determines $V$. This proves
Proposition~\ref{key}.

\subsection{Incidences seen from a fixed direction}\label{popular}

For $V$ put
\[
 B_V=\{q:(q,V)\in\mathcal R\}.
\]
By Proposition~\ref{key}, $B_V$ is a union of punctured lines
through zero in $V_p$, where a punctured line omits its zero
vector. The following consequence will enable us to find
witnesses even when the selected array is restricted to an
arbitrary dense subset of the ambient grid.

\begin{corollary}\label{popularlemma}
There are at least $c_4 H^d$ distinct spaces $V$ satisfying
\eqref{directionscale} for which
\[
 |B_V|\ge c_4 p^k.
\]
One can use constants independent of $p,T$ and of the chosen
unit vector $e$.
\end{corollary}
\begin{proof}
Sum the lower bound in part 3 of Proposition~\ref{key} over at
least half the residues. It gives
\[
 \sum_V |B_V|\gg T^{dk}p^d=H^dp^k.
\]
There are $O(H^d)$ possible $V$ by \eqref{directionscale} and
Lemma~\ref{dircount}, and each contributes at most $p^k$.
Deleting those with $|B_V|<c_4p^k$ for sufficiently small
$c_4$ loses at most half the sum. Division by $p^k$ proves
the claim, decreasing $c_4$ again if needed.
\end{proof}

For $k=1$ a nonempty $B_V$ is all of $V_p\setminus\{0\}$.
For higher $k$ the conclusion need not say this. The entire
lines in $B_V$ will be enough. Simply knowing its cardinality
would present a problem for the difference count in
Section~\ref{denseproof}.

\section{Putting the witnesses in an interior ball}\label{ball}

Fix a ball $B=B(z,\rho n)\subseteq [1,n]^d$ whose integer
points all belong to $X$. Given $u\in\F_p^d$, choose
\[
 S(u)=B\cap(\widetilde u+p\Z^d).
\]
We allow real $z$. The array size is always at most
$(1+n/p)^d$, regardless of the shift. The next argument only
uses the location of the target in the ambient grid, so targets
can be chosen independently of where the ball lies.

\subsection{An orientation for each target}

Choose $0<\eta<\min(1,\rho/(8\sqrt d))$ and a finite
$\eta$-net $\mathcal E$ of the unit sphere. Such a net exists
by compactness, and its size depends only on $d,\rho$. For
example, one can take a maximal $\eta$-separated subset and
bound the number of disjoint balls of radius $\eta/2$ by volume.
For each $e\in\mathcal E$ use the relation $\mathcal R_e$
of Proposition~\ref{key}. Fix $e(Q)$ within $\eta$ of
$(z-Q)/\norm{z-Q}$ when $Q\ne z$, and any net point when
$Q=z$.

If $V\in\mathcal R_{e(Q)}(\bar Q-u)$, the affine flat $Q+V$
comes within $\rho n/4$ of $z$. Indeed it contains a point
obtained from $Q$ by traveling distance $\norm{z-Q}$ in a
unit direction within $2\eta$ of $(z-Q)/\norm{z-Q}$, so the
error is at most
\[
 2\eta\norm{z-Q}\le2\eta\sqrt d\,n<\rho n/4.
\]
If $Q=z$ the conclusion holds without choosing any direction
of travel. In either case let $z_F$ be the orthogonal projection
of $z$ to $F=Q+V$.

\begin{lemma}[Fitting a whole witness]\label{fit}
There is a constant $\kappa>0$, depending only on $d,k,\rho$,
such that if the parameters of Proposition~\ref{key} satisfy
\begin{equation}\label{fitcond}
 r T p^{D/(dk)}\le \kappa n ,
\end{equation}
every $V\in\mathcal R_{e(Q)}(\bar Q-u)$ supplies a witness
\eqref{grid} in $S(u)$ on $Q+V$. The witness does not contain
$Q$.
\end{lemma}
\begin{proof}
Write $q=\bar Q-u$. Since $q\in V_p$, subtracting from $Q$ a
member of $\Gamma_V$ reducing to $q$ gives a point $y$ of $F$
in the coset of $u$. The full intersection of the coset with $F$
is $y+p\Gamma_V$. Indeed, if $y'$ is another such point then
$(y'-y)/p$ belongs to $\Z^d\cap V$.

By \eqref{directionscale} take $k$ independent steps in
$p\Gamma_V$ of norm at most
\[
 R=C p U=C T p^{1+(d-k)/(dk)}=C T p^{D/(dk)}.
\]
Write $z_F-y$ in this frame and round its coefficients. This
gives $y_0$ in the coset at distance at most $kR/2$ from $z_F$.
All combinations of the steps with coefficients $0,\ldots,r-1$
added to $y_0$ have distance at most $krR$ from $z_F$.
Take $\kappa$ small enough that $krR\le\rho n/2$. The entire
witness then lies in $B$. Finally $q\ne0$ by definition of the
relation, so $Q$ is not a member of this coset.
\end{proof}

The lemma uses $k$ independent short steps, without a basis
condition. The rounding takes place in the sublattice they
generate after the desired congruence class has already been
reached. There is no requirement to generate that class using
the short steps themselves.

\subsection{One array at the critical scale}

Fix a positive integer $a$ representing the desired number of
directions for a successful target in one array. Choose
\begin{equation}\label{choice}
 T=B_0 a^{1/(dk)},\qquad
 Z=\frac{x^{dk}}a,\qquad
 c_0 Z^{1/D}\le p\le 2c_0 Z^{1/D}.
\end{equation}
First choose $B_0$ so that $T\ge T_0$ and
$c T^{dk}\ge 2a$ for the constant of Proposition~\ref{key}.
Then choose $c_0>0$ small enough to ensure \eqref{fitcond},
since
\[
 r T p^{D/(dk)}\le B_0(2c_0)^{D/(dk)} n.
\]
For sufficiently large $Z$ the interval contains a prime
$p\ge p_0$ by Bertrand's postulate \cite{bertrand}. One can
apply the integer form at $\fl{c_0 Z^{1/D}}$ since an integer
strictly above that floor is at least $c_0 Z^{1/D}$.
The constants in this choice are independent of $a$.

Since $D>dk$, we may assume $p\le n$ by decreasing $c_0$.
Then
\begin{equation}\label{arraycost}
 |S(u)|\le (1+n/p)^d\ll n^d Z^{-\alpha}
                =n^d(a/x^{dk})^\alpha.
\end{equation}
A uniform choice of $u$ gives a uniform $q=\bar Q-u$ at
every fixed $Q$. Proposition~\ref{key} now gives the following
conclusion.
\begin{lemma}\label{onearray}
For \eqref{choice} with $Z$ sufficiently large and any fixed
target $Q\in G$, the probability that $S(u)$ supplies at least
$2a$ distinct witnessing flats through $Q$ is at least $1/2$.
All these witnesses avoid $Q$ and satisfy the geometry of
Lemma~\ref{fit}.
\end{lemma}

Take $a=t$ and use $m$ independent translates. The expected
number of targets of $X$ that fail in all $m$ trials is at most
$2^{-m}|X|$. In particular, choosing $2^{-m}\le1-\theta$ and
using the union of the arrays proves the upper bound of
Theorem~\ref{main} when $Y$ is sufficiently large. When $Y$
is bounded above, $W_*\gg n^d$ and we take $S=X$. This also
settles the extended ball assertion for every $n$ and the
ordinary problem by using $r=2$. The cube itself satisfies a
ball hypothesis with a fixed positive $\rho$ for $n\ge2$.

\subsection{Why the full-coverage logarithm sees the residue scale}

For these same parameters, fix \emph{every} pair
\[
 (v,e)\in\F_p^d\times\mathcal E.
\]
The event $|\mathcal R_e(v-u)|\ge2a$ is defined without a
target in the physical box. If it holds, the directions work
simultaneously at all $Q$ with $\bar Q=v$ and $e(Q)=e$. Their
individual planes and grid locations are allowed to be different.
Thus the union bound for $m$ independent trials costs only
\begin{equation}\label{smallunion}
 |\mathcal E|p^d 2^{-m},
\end{equation}
rather than $n^d2^{-m}$. With $a=t$, an integer $m\ll1+\log Y$
makes \eqref{smallunion} less than one. This proves
\[
 M_1(X;r,t)\ll W L
\]
for large $Y$. In particular the logarithm for $t=1$ can be
written as $\log(2n/r)$ up to dimensional constants. This is
useful when $r$ is permitted to approach $n$.

\section{Sharing the required multiplicity among arrays}
\label{many}

The preceding construction asks one array to supply the entire
multiplicity $t$ to a given target. A single array with the
smaller requirement $a$ costs a factor $(a/t)^\alpha$ as much.
To take advantage of this we need to know how often a new
translate supplies directions already used at that target.

\subsection{An estimate for repeated directions}

Fix $p,T$ as in \eqref{choice}. For a pair $(v,e)$ as in the
last subsection, suppose a set $\mathcal D$ of directions has
already been collected. For a new independent shift $u$ we have
\begin{equation}\label{repeat}
 \E\abs{\mathcal D\cap\mathcal R_e(v-u)}
       \le |\mathcal D| p^{k-d}.
\end{equation}
In fact for each direction $V$ the event of its return requires
$v-u\in V_p$, and the latter space has $p^k$ elements. No
independence of different directions is used. In particular
\eqref{repeat} holds conditionally on any previous shifts and
any rule for forming $\mathcal D$ from them.

Assume
\begin{equation}\label{repeatcond}
 t p^{k-d}\le a/4.
\end{equation}
While $|\mathcal D|<t$, the probability that the next trial
returns more than $a$ old directions is at most $1/4$ by
Markov's inequality. With probability at least $1/2$ that
trial has at least $2a$ directions in total. Consequently the
conditional probability of adding at least $a$ new directions
is at least $1/4$. The directions have distinct actual spans
over $\R$, which is the required notion of distinctness.

For completeness, if $I_j$ are the indicators of those gains
with the convention that all later trials are counted as gains
once the desired total has been met, then for $m$ trials
\[
 \E\left[2^{-I_j}\mid I_1,\ldots,I_{j-1}\right]\le 7/8,\qquad
 \E\,2^{-\sum_{j=1}^m I_j}\le(7/8)^m.
\]
The second inequality follows by conditioning successively. Thus
\begin{equation}\label{tail}
 \Pr\left\{\sum_{j=1}^m I_j<m/8\right\}
  \le (2^{1/8}\cdot7/8)^m=\exp(-c_5 m)
\end{equation}
with $c_5>0$. This elementary form of the exponential-moment
argument \cite{alonspencer} avoids assuming that gains at different
steps are independent.

\subsection{Choice of parameters for full coverage}

Take $Y$ sufficiently large, and set
\[
 m=\cl{C_5(1+\log Y)},\qquad a=\cl{8t/m}.
\]
Choose $C_5$ large enough that $m\ge8$. Use \eqref{choice} for
this $a$, with the constants already fixed. Since $1\le a\le t$
and $t/a\le m/8$, we have
\begin{equation}\label{rangeZ}
 Y\le Z=Yt/a\le mY .
\end{equation}
In particular $p\gg Y^{1/D}$. The condition \eqref{repeatcond}
is satisfied for $Y$ large, since
\[
 \frac{t}{a}p^{k-d}\ll m Y^{-(d-k)/D}\longrightarrow 0 .
\]
Here and only here the lower threshold on $Y$ may depend on
the fixed constant $C_5$. It does not depend on $t$ except
through $Y$.

For each pair $(v,e)$ start with the empty set of directions
and adjoin the whole set $\mathcal R_e(v-u)$ at each trial.
If the union has fewer than $t$ directions after $m$ trials,
the gain count is below $m/8$ because $ma/8\ge t$.
By \eqref{tail}, \eqref{rangeZ} and the union bound the chance
of any deficient pair is at most
\begin{equation}\label{pairtail}
 |\mathcal E|p^d \exp(-c_5m)
      \ll (mY)^{d/D}\exp(-c_5m).
\end{equation}
Choose $C_5$ so that $c_5C_5>d/D+1$. For all sufficiently
large $Y$ the last quantity is below one. This choice is
compatible with \eqref{repeatcond}, as the latter needs only
a larger threshold. Fix successful shifts.

The total cost is bounded by
\begin{align}
 m n^d(a/x^{dk})^\alpha
   &= W m (a/t)^\alpha \notag\\
   &\ll W m^{1-\alpha}\max(1,m/t)^\alpha
      \ll W L^{1-\alpha}\max(1,L/t)^\alpha .
      \label{batchprice}
\end{align}
Every target $Q$, even if selected, has at least $t$ distinct
directions and hence $t$ distinct witnessing flats by
Lemma~\ref{fit}. Since every point used lies in the prescribed
ball, this proves the support assertion in Theorem~\ref{full}.
If $Y$ is bounded, $W_*\gg n^d$ and $S=X$ gives the required
upper bound. Taking the better of the bound and $|X|$ throughout
proves \eqref{fullbound}.

The transition in \eqref{batchprice} at $t$ of order $L$ has
a simple interpretation. Below that range, an array supplying a
bounded number of directions is already sufficient for one
gain. Above it the number requested per array grows, while the
number of trials needed to control all residue classes remains
logarithmic.

\subsection{An arbitrary allowed exception count}

In applications it can be useful to choose the uncovered mass
between a constant fraction and zero. The same calculation
gives a bound that depends on the allowed mass. We state the
version for arbitrary target weights on $G$.

\begin{corollary}\label{weightedtarget}
Let $\mu$ be a probability measure on $G$ and let $0<\epsilon<1$.
Suppose the prescribed ball is available as in Section~\ref{ball}.
For $Y$ above a fixed constant, there is a selection inside that
ball such that targets of $\mu$-mass at least $1-\epsilon$
each lie on $t$ distinct witness flats, at cost
\[
 O_{d,\rho}\big(W M^{1-\alpha}\max(1,M/t)^\alpha\big),
 \qquad M=\min\{1+\log(1/\epsilon), L\}.
\]
For $M=L$ the selection can be taken to work for all $\mu$
simultaneously.
\end{corollary}
\begin{proof}
When $M=L$ use Theorem~\ref{full}. Otherwise take
$m=\cl{C_6 M}$ in place of the former trial count with
$C_6\ge8$ and $c_5C_6>1$. Then $m\ll L$, so
\eqref{repeatcond} and all choices remain valid for $Y$
sufficiently large. For each fixed $Q$ the failure probability
is at most $\exp(-c_5m)\le\epsilon$ by \eqref{tail}.
Averaging over $\mu$ and the trials gives one realization with
failed mass at most $\epsilon$. The price follows from
\eqref{batchprice}.
\end{proof}

\section{Disjoint witnesses and simultaneous constraints}
\label{disjoint}

The number of distinct flats and the number of disjoint
witnesses on such flats are different parameters. The line
bound \eqref{linecrowd} gives a quantitative passage between
them for the constructed witnesses. Throughout this section
we use the grid definition of witness. For ordinary spanning
we may take an affinely independent subset of each constructed
witness.

\subsection{Deleting selected points}

For $V\in\mathcal R_{e(Q)}(\bar Q-u)$ choose a single grid
$A_V\subset S(u)$ on $Q+V$ by Lemma~\ref{fit}. If a point $P$
belongs to such a grid then $P\ne Q$. Therefore every direction
whose witness contains $P$ contains the real line through zero
spanned by $P-Q$. Proposition~\ref{key} gives
\begin{equation}\label{onepoint}
 \#\{V:P\in A_V\}\le C T^{d(k-1)}.
\end{equation}
This estimate is independent of how the grids were chosen,
provided their directions belong to that same relation at the
fixed residue.

\begin{proposition}\label{robust}
Use the ball hypothesis and take $Y$ sufficiently large.
For every fixed $0<\theta<1$ there is a selection inside the
ball of size $O_{d,\rho,\theta}(W)$ and a set of at least
$\theta |X|$ targets such that the following is true. After
arbitrary deletion of at most $c_7 t^{1/k}$ selected points,
every one of these targets still lies on at least $t$ distinct
witnessing flats. For all targets the corresponding price is
$O_{d,\rho}(WL)$. The positive constant $c_7$ depends only on
$d,k,\rho$.
\end{proposition}
\begin{proof}
Use \eqref{choice} with $a=t$, and repeat translates as in
Lemma~\ref{onearray} and \eqref{smallunion}. For every prescribed
successful target there is one array giving at least $2t$
directions. Fix that array for this target. By \eqref{onepoint}
the number of affected directions is at most
\[
 c_7 t^{1/k} C B_0^{d(k-1)}t^{(k-1)/k}\le t
\]
for a sufficiently small $c_7$. The argument works at once for
every choice of deletions, also when a deleted point was itself
a target.
\end{proof}

The exponent in this deletion guarantee can be traded for
a larger initial multiplicity. In particular, to ask for $t$
surviving directions under deletion of $b$ selected points,
apply Proposition~\ref{robust} with
\[
 t'=\max\{t,\cl{(b/c_7)^k}\}
\]
in the range $x^{dk}/t'$ sufficiently large. The hypotheses
matter here. Taking all of $X$ outside that range, as we did for
ordinary coverage, does not automatically give robustness to
deletions.

\subsection{Extracting disjoint grids}

Within a successful array choose a grid from each of $2t$
directions. Select one grid and remove all grids intersecting it,
then continue until the family is empty. Since each grid has
$r^k$ points, \eqref{onepoint} bounds the number removed at a
step, including the chosen grid, by $C r^k T^{d(k-1)}$. Thus
the number retained is at least
\begin{equation}\label{packing}
 c_8\, t^{1/k}/r^k .
\end{equation}
It is always at least one. For ordinary spanning one can instead
retain $k+1$ points before doing the greedy selection, giving
$\gg t^{1/k}$ pairwise disjoint affinely independent witnesses
of distinct flats. In the line case every pair of distinct
lines through $Q$ meets only at $Q$ and all the grids avoid $Q$.
There one obtains the full $2t$ pairwise disjoint progressions.

The disjointness in \eqref{packing} concerns a single target.
We do not ask for disjoint choices across targets. Such a
condition would change the problem even for ordinary lines,
since a disjoint pair per target would require twice as many
selected points as targets.

\subsection{Several regions and angular restrictions}

One useful feature of Proposition~\ref{key} is that the input
direction need not be chosen from a common center until the
last stage. We give a version for several prescribed balls
illustrating how to impose uniform angular restrictions.

Let $B_i=B(z_i,\rho n)\subseteq[1,n]^d$ for $1\le i\le h$,
where $h$ is fixed. Let $X$ contain the integer points of
their union. For each $Q\in G$ and $i$ choose a unit vector
$e_i(Q)$ such that the ray $Q+\R_{\ge0} e_i(Q)$ comes within
$\rho n/8$ of $z_i$. Fix $0<\gamma<1$. We ask that the
witnesses for region $i$ lie in $B_i$ and that their directions
contain a unit vector within $\gamma$ of $e_i(Q)$.

\begin{corollary}\label{multiballs}
For $Y$ sufficiently large depending on $d,k,\rho,\gamma,h$,
one can meet the preceding requirements with $t$ flats per
region at each target of $G$, all $ht$ flats at a target
distinct, at cost
\[
 O_{d,\rho,\gamma,h}\big(W L^{1-\alpha}\max(1,L/t)^\alpha\big).
\]
For a fixed fraction $\theta<1$ of the targets the analogous
cost is $O_{d,\rho,\gamma,h,\theta}(W)$.
\end{corollary}
\begin{proof}
In each region use a net of mesh
$\eta<\min(\gamma/3,\rho/(32\sqrt d))$. A ray point closest
to $z_i$ can be taken at distance at most $\sqrt d\,n$ from
$Q$, by the formula for projection onto a ray. The orientation
error at that travel distance is at most $2\eta\sqrt d\,n$.
Together with the initial $\rho n/8$ this gives distance
less than $\rho n/4$ from $z_i$. Thus the proof of
Lemma~\ref{fit} applies in each region. It also gives the
required angular bound.

Apply the full construction separately in each ball with
multiplicity $ht$. The replacement multiplies $W$ by $h^\alpha$
and only decreases $L$. In the fixed-fraction version require
a failed fraction at most $(1-\theta)/h$ per region and use the
union bound on the target sets. For every successful target,
take $t$ unused directions in region $1$, then in region $2$,
and so on. At most $(h-1)t$ are ever forbidden by earlier
choices, proving the result.
\end{proof}

\section{Dense sections without an interior ball}\label{denseproof}

We now take $X$ to be any subset of $G$ of cardinality at least
$\delta n^d$. For a fixed $r$ we prove Theorem~\ref{dense} by
finding, within any sufficiently large remaining target set,
one translated array serving a positive proportion of it.
We also give a version uniform in $r$ when holes are allowed
in the witnesses. The distinction between these conclusions is
due entirely to a density theorem in fixed dimension.

\subsection{Three local questions}

Fix a direction $V$ counted in Corollary~\ref{popularlemma}.
Its integer section lattice has minima comparable to $U$.
For a target $Q$ we want the flat $F=Q+V$ to contain a
selected witness in the coset of the shift $u$. There are three
separate questions.
\begin{enumerate}
\item How many such flats contain a sizable population of the
remaining target set?
\item On such a flat, how many residue classes have enough
points to guarantee a selected witness inside one class?
\item At how many targets on this flat can we use a shift from
one of those classes while having $(\bar Q-u,V)\in\mathcal R$?
\end{enumerate}
The third question is important. The count of directions per
target and shift in Proposition~\ref{key} holds for the relation
$\mathcal R$, not for arbitrary pairs with $\bar Q-u\in V_p$.
Restricting to a union of punctured lines will let us answer the
third question without a distribution hypothesis on $X$ modulo $p$.

We fix a unit $e$ and, say, $\eta=1/2$ in this section. The
orientation is immaterial. All constants supplied by
Proposition~\ref{key} are now dimensional. A direction satisfying
Corollary~\ref{popularlemma} will be called popular, so that
\begin{equation}\label{pop}
 |B_V|\gg p^k,\qquad h(V)\asymp H,\qquad
 \lambda_i(\Gamma_V)\asymp U.
\end{equation}
Define the additional scale
\begin{equation}\label{Jdense}
 J=\frac{n}{pU}=\frac{n}{T p^{D/(dk)}} .
\end{equation}
We will take $J$ at least a sufficiently large constant in the
ordinary case. In the grid case it must exceed a threshold
depending on the pattern size. All estimates until we choose
parameters hold for $J\ge1$ unless a higher threshold is
specified. Notice the identities
\[
 \frac{n^k}{H}=p^k J^k,\qquad
 n^{d-k}H\cdot p^k J^k=n^d.
\]

\begin{lemma}[Residue populations]\label{slots}
Let $V$ be popular. There are at most $C n^{d-k}H$ affine
translates meeting $G$. Each contains at most $C p^k J^k$
grid points, and the points in any one residue class on that
flat number at most $C J^k$.
\end{lemma}
\begin{proof}
The first assertion is Lemma~\ref{parallelnumber}, since
$\lambda_k(\Gamma_V)\ll U\le n$. For the second assertion use
\eqref{vor} centered at any grid point of the flat and a radius
$\sqrt d\,n$. For the last use the same argument with
$p\Gamma_V$ in place of $\Gamma_V$. Its last minimum is
$O(pU)=O(n)$ and its covolume is comparable to $p^k H$.
All shifts are allowed in \eqref{vor}.
\end{proof}

\subsection{Finding a grid within a single class}

The finite form of the multidimensional Szemer\'edi theorem
\cite{fk,gowers} implies that for each positive $\omega$ and
fixed $k,r$ there is $N_0$ such that any subset of $[N]^k$
of size at least $\omega N^k$, $N\ge N_0$, contains
\[
 b+m\{0,\ldots,r-1\}^k,\qquad b\in\Z^k,\quad m\in\Z_{>0}.
\]
This is applied to the indicated fixed finite configuration,
including all $k$ unit vectors since $r\ge2$. Any integer
translates of intervals of equal length can be used by
translation. For $k=1$ the corresponding input is
Szemer\'edi's theorem \cite{sz}. We use no quantitative
dependence of $N_0$ on $r$.

\begin{lemma}\label{slotgrid}
Fix $\nu>0$. Suppose $A\subseteq F\cap G$ is contained in
one residue class modulo $p$, $F$ has popular direction $V$,
and $|A|\ge\nu J^k$.
\begin{enumerate}
\item For $J$ sufficiently large in terms of $d,\nu$, $A$
contains $k+1$ affinely independent points.
\item For each fixed $r$ and $J$ sufficiently large in terms
of $d,\nu,r$, $A$ contains a witness \eqref{grid}.
\item There are constants $c_\nu,C_\nu>0$ depending only on
$d,\nu$ such that for $J\ge C_\nu r$, $A$ contains a spanning
subset of density at least $c_\nu$ in an affine grid
\eqref{grid} of side $r$. In this assertion the unoccupied
positions need not belong to $G$.
\end{enumerate}
\end{lemma}
\begin{proof}
All differences of points of $A$ belong to $p\Gamma_V$. By
\eqref{pop} they have length at least $c pU$ when nonzero.
If $A$ is contained in a proper hyperplane of $F$, packing
in that hyperplane gives
\[
 |A|\ll (1+n/(pU))^{k-1}\ll J^{k-1}.
\]
This proves part 1.

Choose independent vectors $w_1,\ldots,w_k$ of $p\Gamma_V$
of lengths at most $C pU$. Their integer span $N$ has
\[
 (pU)^k\ll \det(p\Gamma_V)\le \det N\ll(pU)^k.
\]
Thus $[p\Gamma_V:N]$ is bounded by a dimensional constant.
Take one translate of $N$ containing at least a fixed positive
proportion of $A$ and one point $b$ of $A$ in that translate.
Every other point there has the form $b+\sum_i z_i w_i$ with
integer $z_i$. Cramer's rule in orthonormal coordinates in $V$
yields
\[
 |z_i|\ll \frac{n(pU)^{k-1}}{(pU)^k}=J.
\]
Indeed the difference being expressed has norm at most
$\sqrt d\,n$ and the determinant in the denominator is at
least a constant times $(pU)^k$.

The index vectors therefore occupy density at least
$c'_d\nu$ in an integer cube of side $N_1\asymp_d J$.
For part 2 choose $J$ so that the multidimensional
Szemer\'edi theorem applies there, and map the resulting
homothetic copy back to the affine flat. The integer steps
$m w_i$ are independent.

For part 3, suppose first that $r$ exceeds a large constant
depending on $\nu,d$. Enlarge the index cube on its upper
faces to the next multiple of $r$ in each coordinate.
When $N_1\ge r$, this costs a factor at most $2^k$ in
density. Partition the enlargement into equal integer blocks
of side $r$. Some block contains at least
$c'_d\nu\,2^{-k}r^k$ of our indices, and for sufficiently
large $r$ that quantity exceeds $r^{k-1}$. These indices span
the whole $k$-flat and give the desired occupied positions
after mapping back. For bounded $r$ use part 1. Any $k+1$
affinely independent points form the origin and first neighbors
of an affine $r$-grid. Their relative density is bounded below
over this remaining finite range of $r$. This completes the
proof after adjusting constants.
\end{proof}

In part 3 the containing grid is only a convenient coordinate
system. All marked positions belong to the original target
set. This is an instance of Definition~\ref{separated}. In
part 2 the complete witness, including every position, is
inside $A$.

\subsection{Differences along a positive proportion of lines}

Let $E$ be a $k$-dimensional vector space over $\F_p$ and
let $E_0$ be a translate of $E$. The linear subspaces in this
lemma are over the finite field.

\begin{lemma}\label{difference}
Suppose $B\subseteq E\setminus\{0\}$ is a union of punctured
lines through zero and $|B|\ge\xi p^k$. If $A\subseteq E_0$
has $|A|\ge\zeta p^k$, then for $p\ge2/\zeta$,
\[
 \#\{(v,u)\in A^2:v-u\in B\}\ge
      \tfrac12\xi\zeta^2 p^{2k}.
\]
\end{lemma}
\begin{proof}
Fix one line direction occurring in $B$. If $n_i$ are the
populations of its $p^{k-1}$ parallel translates in $E_0$,
the number of ordered distinct pairs on these lines is
\[
 \sum_i n_i(n_i-1)
 \ \ge\ |A|^2/p^{k-1}-|A|
 \ \ge\ |A|^2/(2p^{k-1}).
\]
The last inequality uses $|A|\ge2p^{k-1}$. Every such pair
has difference in $B$, and the nonzero difference uniquely
determines the direction. Summing over
$|B|/(p-1)\ge\xi p^{k-1}$ directions proves the estimate.
\end{proof}

If $B$ were just a set of positive density, an interval
restriction on a single coordinate of $A$ could prevent all
differences from lying in $B$. It is the invariance under all
nonzero scalars, inherited from \eqref{pair}, that gives
Lemma~\ref{difference} without an extra hypothesis on $A$.

\subsection{An array inside a dense set}

Let $Y_0\subseteq G$ with $|Y_0|\ge\delta_0 n^d$ for a fixed
$\delta_0>0$. We use the subscript to distinguish this set
from the scale $Y$ in \eqref{scales}. Constants in the next
argument can depend on $\delta_0$. For a shift $u$ take
\[
 S_{Y_0}(u)=\{Q\in Y_0:\bar Q=u\}.
\]
For a target $Q\in Y_0$ let $N(Q,u)$ count the $V$ with
$(\bar Q-u,V)\in\mathcal R$ for which $Q+V$ contains the
desired witness in $S_{Y_0}(u)$. This witness may be ordinary,
a complete grid of fixed side, or a dense part of a grid
in the sense of Lemma~\ref{slotgrid}(3).

\begin{proposition}\label{densearray}
There are constants $c_9,C_9>0$ depending only on $d,k,\delta_0$
such that
\begin{equation}\label{densestats}
 N(Q,u)\le C_9 T^{dk},\qquad
 \sum_{Q\in Y_0}\ \sum_{u\in\F_p^d} N(Q,u)
     \ge c_9 n^d p^d T^{dk}.
\end{equation}
Here $p$ exceeds a fixed threshold depending on $d,k,\delta_0$,
$T\ge T_0$, and the following lower bounds on $J$ are sufficient:
\begin{itemize}
\item a constant depending on $d,k,\delta_0$ for ordinary witnesses,
\item a constant depending on $d,k,\delta_0,r$ for complete grids,
\item a constant depending on $d,k,\delta_0$ times $r$ for dense
parts of grids, with a fixed positive occupied fraction depending
only on $d,k,\delta_0$.
\end{itemize}
\end{proposition}
\begin{proof}
The upper bound is part 3 of Proposition~\ref{key}. For the
lower bound let $V$ be popular. By Lemma~\ref{slots} there
are at most $C n^{d-k}H$ parallel flats meeting $G$. Those
with fewer than $\gamma p^k J^k$ points of $Y_0$ contain in
total at most
\[
 C\gamma n^{d-k}H p^k J^k=C\gamma n^d
\]
such points. Choose $\gamma>0$ with $C\gamma\le\delta_0/2$.
The remaining flats, called rich here, number at least
$c n^d/(p^k J^k)$ by the individual upper bound of
Lemma~\ref{slots}.

Fix a rich flat $F$. Its integral points form a single
translate of $\Gamma_V$. Their residues constitute a translate
of $V_p$ of size $p^k$. Put
\[
 A_F=\{v:\#\{Q\in F\cap Y_0:\bar Q=v\}\ge(\gamma/2)J^k\}
\]
inside this translate. The omitted classes together contain
at most $(\gamma/2)p^k J^k$ points. Since a class contains
at most $C J^k$ points, we have $|A_F|\ge\zeta p^k$ for some
fixed $\zeta>0$. For each $u\in A_F$, the points of residue
$u$ in $F\cap Y_0$ contain the required witness by
Lemma~\ref{slotgrid} with $\nu=\gamma/2$, using the stated
threshold on $J$.

Apply Lemma~\ref{difference} to $A_F$ and $B_V$ using
\eqref{pop}. There are $\gg p^{2k}$ admissible ordered pairs
$(v,u)$. For each one, every target $Q$ of residue $v$ in
$F\cap Y_0$ satisfies $(\bar Q-u,V)\in\mathcal R$ and has
a witness in the array of residue $u$. We count at least
$(\gamma/2)J^k$ such targets. With $V$ fixed, a pair $(Q,u)$
determines $F$ and $v$, so this counting does not overcount
its contribution to $N(Q,u)$.

The rich flats for this one direction therefore contribute
at least a constant times
\[
 \frac{n^d}{p^k J^k}\cdot p^{2k}J^k=n^dp^k.
\]
By Corollary~\ref{popularlemma} there are $\gg H^d$ popular
directions. Multiplying and using \eqref{incidencescale}
gives \eqref{densestats}.
\end{proof}

\subsection{From incidences to coverage}

There are at most $n^d p^d$ pairs $(Q,u)$ in
\eqref{densestats}. Those with
$N(Q,u)<(c_9/2) T^{dk}$ account for at most half the lower
bound on the sum. By the upper bound, at least
$c_9 n^d p^d/(2 C_9)$ pairs meet this threshold. Thus
there is a shift $u$ with at least $c_{10} n^d$ successful
targets in $Y_0$, where $c_{10}>0$ depends only on
$d,k,\delta_0$.

For Theorem~\ref{dense} take $\delta_0=(1-\theta)\delta$.
Use \eqref{choice} with $a=t$, choosing $B_0$ large enough
also to make $(c_9/2)T^{dk}\ge t$. Decrease $c_0$ as necessary
to make $J$ satisfy the appropriate lower bound. This is possible
independently of $t$ since
\[
 J=\frac{n}{T p^{D/(dk)}}\ge\frac{r}{B_0(2c_0)^{D/(dk)}}.
\]
For fixed $r$ a threshold given by the multidimensional
Szemer\'edi theorem is allowed. After these choices the prime
exists and is large enough when $Y$ exceeds a constant with
the indicated dependencies. Otherwise take $S=X$.

Start with $Y_0=X$ and take the successful array in this set.
Remove from the target set all points it covers. As long as
the remaining cardinality exceeds $(1-\theta)|X|$, the argument
applies with the same lower density $\delta_0$. In each step
at least $c_{10}n^d$ targets are removed. At most
$\cl{1/c_{10}}$ steps suffice. The union of the arrays, each
of cost $O(W)$ by \eqref{arraycost}, proves
Theorem~\ref{dense}. This proof uses no density assumption
at the final unserved targets.

We record separately the conclusion when the size of the
pattern may vary.
\begin{corollary}\label{holes}
Fix $\theta,\delta$ as in Theorem~\ref{dense}. There exists
$\beta=\beta(d,k,\theta,\delta)>0$ such that for every
$X\subseteq G$ of density at least $\delta$, and uniformly
in $n,r,t$, the fixed-fraction minimum is $\asymp W_*$ when
a witness requires a spanning subset of at least $\beta r^k$
selected points in an affine $r$-grid. Unoccupied positions
are unrestricted.
\end{corollary}
\begin{proof}
Use the third case of Proposition~\ref{densearray} throughout
with $\delta_0=(1-\theta)\delta$. Its occupied fraction is
uniform in $r$, and $c_0$ can be chosen independently of $r$
since the threshold is linear in $r$. The lower bound is
Theorem~\ref{incidence} in normalized index coordinates with
$\sigma=1$.
\end{proof}

For the square grid and ordinary lines Theorem~\ref{dense}
gives the fixed-fraction analogue of the first question of
\cite[Problem 12.3]{ganz}. The deterioration of the constants
as $\theta$ approaches one prevents passage to full coverage
by this argument.

\section{Boxes with unequal side lengths}\label{boxes}

The direction count admits some anisotropy. We give uniform
bounds in a range of boxes where every side is still long
relative to the chosen modulus. This range also supplies the
terminal step in a recursion that removes the logarithm for
lines. We do not need a classification of the optimal costs of
all box shapes.

Let $\mathcal B$ be a product of $d$ integer intervals of
lengths $n_i$, measured by cardinality. Put
\[
 N=(n_1\cdots n_d)^{1/d},\qquad
 A=\operatorname{diag}(N/n_1,\ldots,N/n_d),
\]
\[
 M=\max_i\max\{n_i/N,N/n_i\}.
\]
Then $\det A=1$, and $A\mathcal B$ is a portion of the
lattice $\mathcal L=A\Z^d$ in a box of Euclidean diameter at
most $\sqrt d\,N$. Work in these transformed coordinates,
but keep the residue labels of the original integer points.
Affine independence, the grid property, and the number of
distinct flats through a point are preserved by $A$.

For this section replace $n$ by $N$ in \eqref{scales}--\eqref{Wstar}
and write $x=N/r$. The variables $W,W_*,Y,L$ refer to this
scale. Assume $2\le r\le\min_i n_i$.

\begin{theorem}\label{boxesmain}
There is a constant $\varepsilon_d>0$ such that, whenever
\begin{equation}\label{anis}
 1\le t\le x^{dk},\qquad M\le Y^{\varepsilon_d},
\end{equation}
one has
\begin{align*}
 M_\theta(\mathcal B;r,t)&\asymp_{d,\theta} W
                 &&(0<\theta<1),\\
 W\ll_d M_1(\mathcal B;r,t)&\ll_d
      W L^{1-\alpha}\max(1,L/t)^\alpha .
\end{align*}
The constants do not depend on the individual side lengths.
For ordinary spanning take $r=2$.
\end{theorem}

The proof has two uniformity issues. The shortest vector of
$\mathcal L$ may tend to zero. Also the nonintegral vectors used
in \eqref{framebox} now have to be distinguished from a scaled
copy of $\mathcal L$, which can have very different spacings
along different axes. We treat the first issue with the gap
factor in \eqref{shearbound}, and the second by counting in a
box containing the relevant ball.

\subsection{Height counts above the distortion scale}

We first isolate the estimates for $\mathcal L$. We write
$h_A(V)=h_{\mathcal L}(V)$ for a direction in the transformed
coordinates. No integrality of $h_A(V)^2$ is assumed.

\begin{lemma}\label{distortion}
There exists $\delta_d>0$ with the following property. For
$H\ge1$ and $M\le H^{\delta_d}$,
\begin{align}
 \#\{V:h_A(V)\le H\}&\ll_d H^d,\label{aa1}\\
 \#\{V:h_A(V)\le H,\ \lambda_k(\mathcal L\cap V)>B H^{1/k}\}
     &\ll_d (B^{-1/2}+H^{-\delta_d})H^d,\label{aa2}\\
 \sum_{h_A(V)\le H}h_A(V)^{-1}&\ll_d H^{d-1},\label{aa3}
\end{align}
for $B\ge1$, where $V$ runs over spaces rational for $\mathcal L$.
\end{lemma}
\begin{proof}
The bound $\lambda_1(\mathcal L)\ge1/M$ and the proof of
Lemma~\ref{dircount} after scaling by $M$ give the crude bounds
\begin{align*}
 \#\{V:h_A(V)\le J\}&\ll_d M^{kd}J^d,\\
 \#\{V:h_A(V)\le J,\ \lambda_k(\mathcal L\cap V)>B J^{1/k}\}
    &\ll_d M^{kd}B^{-1/2}J^d.
\end{align*}
They hold for all $J>0$. For spaces with
$\lambda_1(\mathcal L\cap V)\ge M$, the factor $M^{kd}$ can
be dropped in both inequalities. Indeed in the dyadic proof the
smallest dyadic scale $2^{m_1}$ is now at least $M/2$. For every
$R\ge M/2$,
\[
 \#(\mathcal L\cap B(0,R))\le\prod_i(1+2R n_i/N)
      \le (4R)^d ,
\]
as $R n_i/N\ge1/2$ and $\prod_i(n_i/N)=1$.
The frame count \eqref{shearbound} and both gap summations
therefore have uniform constants in this range.

It remains to bound the contribution of spaces with first
minimum below $M$. For heights $\le H^{1/2}$ the crude bounds
give a total count and a reciprocal sum of at most
\[
 C_d M^{kd} H^{d/2},\qquad
 C_d M^{kd} H^{(d-1)/2},
\]
respectively. The reciprocal estimate follows by dyadic summation
all the way to zero, including heights below one. For $k=1$
there are no further exceptional spaces if $\delta_d<1/2$,
since height equals the only minimum.

Let $k\ge2$ and consider a shell $J/2<h_A(V)\le J$ with
$H^{1/2}\le J\le H$. An exceptional space satisfies
\[
 M\lambda_k(\mathcal L\cap V)^{k-1}>J/2,
\]
and therefore
\[
 \lambda_k(\mathcal L\cap V)>
 2^{-1/(k-1)}\left(\frac{J^{1/k}}{M}\right)^{1/(k-1)}J^{1/k}.
\]
Using the crude tail bound, or the crude count if the multiplier
is less than one, gives an exceptional population at most
\[
 C_d M^{kd+1/(2(k-1))}J^{-1/(2k(k-1))}J^d.
\]
Choose, for example, $\delta_d=1/(100d^4)$. Since $k\le d-1$
and $M\le H^{\delta_d}$, the factor before $J^d$, apart from
$C_d$, is at most $H^{-\delta_d}$. Indeed it suffices that
\[
 \delta_d\big(kd+1/(2(k-1))+1\big)\le1/(4k(k-1)).
\]
Summing over descending dyadic shells gives exceptional count
$O_d(H^{d-\delta_d})$ and reciprocal sum
$O_d(H^{d-1-\delta_d})$. The same bounds include the smaller
heights considered above. Combining with the uniform estimates
off the exceptional set proves all three inequalities.
\end{proof}

\subsection{The lower bound for a box}

A nonzero polynomial of degree $l$ vanishes on at most
$l|\mathcal B|/\min_i n_i$ points of $\mathcal B$. The proof
is the same leading-coefficient induction as for the cube,
dividing each fiber count by the length of that side. This
also holds after an invertible linear transformation by
composition. Thus for $l\le c r$ the loss can be made a
prescribed small fraction of $|\mathcal B|$.

The partition argument applies without change in the transformed
coordinates and Lemma~\ref{population} holds with $h_A(V),N$
in place of $h(V),n$. Its proof requires just the diameter bound,
the existence of spanning points, and \eqref{vor}. To use
\eqref{aa3} we now split at the predicted critical height
\[
 H_*=\frac{W^{k/d}}{r^k}
    =x^k Y^{-k/D}
    =x^{k(d-k)/D}t^{k/D}.
\]
The identity uses $W=N^d Y^{-d/D}$. In particular
$H_*\ge Y^{(d-k)/(dD)}$ since $Y\le x^{dk}$.
Choose $\varepsilon_d\le\delta_d(d-k)/(dD)$ for all
$1\le k<d$. The inequality in \eqref{anis} then implies
$M\le H_*^{\delta_d}$.

If $s\ge \theta N^d/4$ the result follows from $W\le N^d$.
Otherwise the count leading to \eqref{split} gives
\[
 t N^{d-k}
 \ll_{d,\theta}
 \frac{s}{r^k}H_*^{d-1}
       +\frac{s^{k+1}}{r^{k(d+1)}H_*}.
\]
Both right hand terms equal $tN^{d-k}$ at $s=W$, by the
definition of $H_*$. Dividing gives
$1\ll_{d,\theta}s/W+(s/W)^{k+1}$, as desired. Taking a
predicted height avoids imposing a distortion condition at
scales determined by an unknown small $s$.

\subsection{Regular residues in the stretched lattice}

Consider the pair
\[
 \mathcal L=A\Z^d\subseteq A\Lambda_q,\qquad
 M_{q,A}=p^{1/d}A\Lambda_q .
\]
Suppose $M\le p^\zeta$ with $0<\zeta<1/d$. Uniformly in
this range, for all sufficiently large $p$ at least $3p^d/4$
nonzero residues have $\lambda_1(M_{q,A})\ge b_d$ for some
$b_d>0$. In detail a shorter vector gives an integer $v\ne0$
with $\bar v\in\langle q\rangle$ and
\[
 |v_i|<b_d p^{1-1/d} n_i/N\quad\text{for all }i.
\]
All the bounds on the right are less than $p$ and grow
uniformly as $p\to\infty$. The residue of $v$ is nonzero.
Multiplying the side counts gives at most
$C_d b_d^d p^{d-1}$ choices since the aspect factors have
product one. Each allows at most $p-1$ residues $q$, proving
the regularity estimate on decreasing $b_d$.

The lattice $M_{q,A}$ has determinant one. For regular residues
the covering radius is therefore bounded as in
Lemma~\ref{typical}. In the first ball of \eqref{framebox}
we now omit $p^{1/d}A\Z^d$. In a ball of radius $\delta_0 T$
at any center the number of omitted vectors is at most
\[
 \prod_i(1+2\delta_0 T p^{-1/d}n_i/N)
 \le (1+2\delta_0 T p^{-1/d+\zeta})^d.
\]
This is at most $c_1 T^d/2$ on taking first $T_0$ and then
$p_0$ large, for a fixed choice such as $\zeta=1/(2d)$.
All estimates on frames in $M_{q,A}$ now hold as in
Section~\ref{residues}. Rationality and reduction modulo $p$
are read by applying $A^{-1}$ first. In particular
$V_p$ in transformed coordinates means $(A^{-1}V)_p$,
and the covolume ratio for the two section lattices is again
$p$ when $q\in V_p$.

When passing back to $\mathcal L$ in \eqref{heightbefore}
use \eqref{aa2} at $2^kH$ instead of Lemma~\ref{dircount}.
This is allowed if $M\le H^{\delta_d}$. The discarded proportion
of pairs relative to $T^{dk}p^d$ is now
\[
 O_d(B^{-1/2}+H^{-\delta_d})
\]
with $B$ the chosen large cutoff in \eqref{aa2}. First fix
$B$ large and then take $p$ large, since $H\ge p^{1-k/d}$.
We obtain Proposition~\ref{key} in transformed coordinates
with uniform constants provided
\begin{equation}\label{aspreq}
 M\le p^{1/(2d)},\qquad M\le H^{\delta_d}.
\end{equation}
In its statement $\Gamma_V$ is replaced by $\mathcal L\cap V$.
The upper count at a regular $q$ still uses
Lemma~\ref{dircount} for $M_{q,A}$, whose shortest vector has
a uniform positive lower bound.

\subsection{Completing the box construction}

Take $Y$ large and use \eqref{choice} for $a=t$ or the
choice in Section~\ref{many}, always with $x=N/r$.
Since $p\gg Y^{1/D}$ and $H\ge p^{1-k/d}$, conditions
\eqref{aspreq} follow from $M\le Y^{\varepsilon_d}$ for
$Y$ large enough if
\[
 \varepsilon_d<
 \min_{1\le k<d}\left\{
 \frac{1}{2dD},\frac{\delta_d(d-k)}{dD}\right\}.
\]
Here $D$ in the minimum depends on $k$. We may decrease
$\varepsilon_d$ further so that
$\varepsilon_d<(d-k)/(dkD)$ for all $k$. Then
\[
 p\ll x^{dk/D},\qquad
 \min_i n_i\ge N Y^{-\varepsilon_d}
    \ge r x^{1-dk\varepsilon_d},
\]
so $p\le\min_i n_i$ for $Y$ large. Every array costs at most
\[
 \prod_i(1+n_i/p)\le 2^d N^d/p^d.
\]

The transformed continuous box between the first and last
grid coordinates on each axis has side lengths
$N(1-1/n_i)\ge N/2$. It contains a ball of radius $N/4$
with all its $\mathcal L$-points in the transformed grid.
Apply Lemma~\ref{fit} in these coordinates using the transformed
relation. The congruence condition still lets one subtract a
member of $\mathcal L\cap V$ to reach the desired coset.
All estimates on distances and step lengths now refer to the
transformed Euclidean metric. The net, repetitions and argument
for distinct directions are unchanged because the labels of
lattice points still range over $\F_p^d$, and the dimension
of each $V_p$ is $k$. On transforming back we obtain the
required affine grids with integer points of $\mathcal B$.
This proves the upper bounds of Theorem~\ref{boxesmain} for
large $Y$. For bounded $Y\ge1$ take the whole box.

\section{Full coverage by lines with long progressions}\label{lines}

For lines one can cover the interior of each box
\emph{deterministically} by one array at the predicted scale.
The cost of resolving the remaining boundary layers can then
be made small. We use the terminal case of
Theorem~\ref{boxesmain} after stopping the recursion early.
Only the line version of the box theorem is needed here.
We include the details both to distinguish progression
witnesses from arbitrary sets of collinear marks and to
explain where the difficulty changes for higher-dimensional
flats.

For a box $\mathcal B$ let $P_r(\mathcal B)$ be the minimum
number of marks when each point off the selection must be on
a line containing a marked arithmetic progression of exactly
$r$ terms with a nonzero vector step. A line with a longer
marked progression qualifies by truncation. Let $A_r(\mathcal B)$
denote the corresponding minimum for any $r$ distinct
collinear marks.

\begin{theorem}\label{linefull}
For fixed $d\ge2$ and $2\le r\le n$,
\[
 A_r(G)\asymp_d P_r(G)
       \asymp_d n^{d(d-1)/(2d-1)}r^{d^2/(2d-1)} .
\]
More generally there is $\gamma_d>0$ such that if $\mathcal B$
has the notation of Section~\ref{boxes} and $M\le (N/r)^{\gamma_d}$
with $2\le r\le\min_i n_i$, then
\[
 A_r(\mathcal B)\asymp_d P_r(\mathcal B)
       \asymp_d N^{d(d-1)/(2d-1)}r^{d^2/(2d-1)} .
\]
\end{theorem}

The first assertion for $r=2$ recovers the order of the
ordinary line problem already known from \cite{gsx}. The
construction below asks for a progression even when $r$
grows, but the target need not lie between marked endpoints.
For $d=3$ the expression is $n^{6/5}r^{9/5}$, giving the
exponent $9/5$ in the multiplicity parameter of
\cite[Problem 15.2]{ganz}. In particular these two parameters
cannot uniformly have the exponents $6/5$ and $7/5$
respectively. The lower bound for arbitrary collinear marks
will follow from the incidence estimate in Section~\ref{lower}.

\subsection{The weight of a subbox}

Write $V(B)$ for the number of lattice points in a box $B$,
$N(B)=V(B)^{1/d}$ and $x(B)=N(B)/r$. Define
\[
 b=\frac{d-1}{2d-1},\qquad
 w(B)=r^d\left(V(B)/r^d\right)^b.
\]
The desired cost in Theorem~\ref{linefull} is $w(\mathcal B)$.
A box with one side shrunk by a factor $\lambda$ has weight
shrunk by $\lambda^b$. Choose a fixed $\sigma\in(0,1/4)$ so
small that
\begin{equation}\label{weightdrop}
 2d\,\sigma^b\le\frac12.
\end{equation}
For each axis form two children of $B$, consisting of the
first and last $\fl{\sigma a_i}$ layers on that axis, where
$a_i$ is the side cardinality. The other intervals are
unchanged. Overlaps among children are immaterial. The sum
of the weights of the children is at most $w(B)/2$.

We need only a small power of the aspect ratio to stay
available. Fix $\gamma'>0$ so small that
\begin{equation}\label{lineaspect}
 \gamma'<\min\left\{d\varepsilon_d,\
                    \frac{d-1}{2d-1},\frac{1}{2d-1}\right\}.
\end{equation}
Here $\varepsilon_d$ is from Theorem~\ref{boxesmain}.
Take $\gamma_d=\gamma'/2$ for the initial box. For $x=N/r$
below a fixed large threshold the entire initial box has
cost $O_d(w(\mathcal B))$. Henceforth $x$ is large, and we
stop making children at depth
\begin{equation}\label{stop}
 l=\cl{\log_2(\log x)} .
\end{equation}

\begin{lemma}\label{geometryrec}
For all boxes reached up to and including depth $l$,
$x(B)$ tends uniformly to infinity with $x$, all side
cardinalities exceed $r$, and the aspect parameter of $B$
is at most $x(B)^{\gamma'}$.
\end{lemma}
\begin{proof}
At each shrink, $\fl{\sigma a_i}\ge(\sigma/2)a_i$ once
$a_i\ge2/\sigma$. The proposed lower bound for every side
up to depth $l$ is
\[
 (\sigma/2)^l \min_i n_i
   \ge r (\sigma/2)^l x^{1-\gamma_d}.
\]
This tends to infinity even after division by $r$, so the
floor estimate used to obtain it is justified inductively.
Also $N(B)\ge(\sigma/2)^l N$, and every side and its
geometric mean lie between $(\sigma/2)^l$ times their
original values and their original values. Thus the aspect
parameter is at most $(2/\sigma)^l x^{\gamma_d}$. Since
$(2/\sigma)^l$ is bounded by a fixed power of $\log x$,
this is at most $((\sigma/2)^l x)^{\gamma'}$ for large $x$.
\end{proof}

\subsection{A single coset in the interior}

For a nonterminal box choose a prime $p$ in the interval
\begin{equation}\label{lineprime}
 c x(B)^{d/(2d-1)}\le p\le 2c x(B)^{d/(2d-1)}
\end{equation}
with fixed $c$ so small that $(2c)^{2d-1}<\sigma^d$.
Let
\[
 u_i=\fl{\frac{\sigma a_i}{rp}}.
\]
By Lemma~\ref{geometryrec} and \eqref{lineaspect}, the
unfloored quantities tend to infinity uniformly, since
\[
 \frac{a_i}{rp}\gg
 x(B)^{(d-1)/(2d-1)-\gamma'}.
\]
They are also $o(p)$ uniformly, since
\[
 \frac{a_i}{rp^2}\ll x(B)^{-1/(2d-1)+\gamma'}.
\]
Therefore $1\le u_i<p$ and $a_i\ge p$ for all the boxes
under consideration. The cost of marking $B\cap p\Z^d$ is
at most
\begin{align}
 \prod_i(1+a_i/p)
 &\ll_d V(B)/p^d\notag\\
 &\ll_d r^d x(B)^{d-d^2/(2d-1)}
    =w(B).\label{linecost}
\end{align}

Take $Q\in B$ outside all children and not already marked.
Then $\bar Q\ne0$. Consider the image of
$\prod_i\{0,\ldots,u_i\}$ in the quotient
$\F_p^d/\langle\bar Q\rangle$. The source has size
\[
 \prod_i(u_i+1)>
 \frac{\sigma^d V(B)}{r^d p^d}
       > p^{d-1},
\]
where the last step follows from \eqref{lineprime}. Thus
two distinct vectors have the same image. Their difference
$v$ is nonzero and satisfies
\[
 |v_i|\le u_i,\qquad \bar v=\lambda\bar Q
             \quad\text{for some }\lambda\in\F_p^\times .
\]
The scalar is nonzero since $u_i<p$ and $v\ne0$.

For each integer $1\le j\le rp$, $Q+jv$ lies in $B$. Indeed
the coordinate displacement is at most $rp u_i\le\sigma a_i$,
hence at most $\fl{\sigma a_i}$, and $Q$ is outside the
corresponding boundary layers. Exactly $r$ of these integers
satisfy $j\equiv-\lambda^{-1}\pmod p$. The associated points
form a progression of $r$ marks with step $p v$ on the line
through $Q$. This establishes coverage of the nonboundary
part of $B$. The same short-direction principle occurs in
\cite{ganz,gsx}. The present application leaves enough length
in the box for all $r$ terms.

\subsection{Paying for the last level}

At a terminal box $B$ the aspect parameter is at most
$x(B)^{\gamma'}\le x(B)^{d\varepsilon_d}$.
With $k=1$ and $t=1$ the box scale $Y$ is $x(B)^d$, so
Theorem~\ref{boxesmain} applies and supplies a full progression
cover at cost
\[
 O_d\big(w(B)(1+\log x(B))\big)
       =O_d\big(w(B)\log x\big).
\]
The aggregate weight of level $j$ is at most
$2^{-j}w(\mathcal B)$ by \eqref{weightdrop}. Summing
\eqref{linecost} and the terminal costs yields
\[
 O_d\left(w(\mathcal B)
    \left(\sum_{j=0}^{l-1}2^{-j}+2^{-l}\log x\right)\right)
   =O_d(w(\mathcal B)).
\]
Every target is served at a nonterminal stage or lies in a
terminal box. All marks belong to the original box. This proves
the upper bound for $P_r$.

Finally $A_r\le P_r$. The lower estimate for $A_r$ on the
cube is Theorem~\ref{incidence} with $t=1$, $k=1$. For the
box, repeat the lower-bound proof of Theorem~\ref{boxesmain}
using the line version of \eqref{flatcount}. It only counts
consecutive selected points in open intervals and hence works
unchanged under the transformation $A$. Since the hypothesis
on $M$ implies \eqref{anis} with $k=t=1$, the same lower
bound applies. This completes the proof of
Theorem~\ref{linefull}.

\subsection{Why the argument does not automatically extend to planes}

A direct use of the interior step for $k=2$ would require
two short independent vectors with a joint modular incidence.
Finding a single linear congruence for the normal gives much
less. We illustrate the distinction at the exact prime scale
of the plane problem.

\begin{proposition}\label{onecosetfail}
For every fixed $C>0$ and all sufficiently large primes $p$
there is $q\ne0$ in $\F_p^3$ for which no plane direction
$V$ with $q\in V_p$ has
$\lambda_2(\Gamma_V)\le C p^{1/6}$. Consequently for
$n$ between $p$ and $C' p^{7/6}$ a single coset of $p\Z^3$
in the cube, with any shift, cannot give ordinary plane
coverage of all targets for large $p$ depending on $C'$.
\end{proposition}
\begin{proof}
Take $u=\fl{p^{1/4}}$, $v=\fl{p^{5/8}}$ and
$q=\overline{(v,u,1)}$. If a plane as asserted existed,
take a primitive normal $(a,b,c)$ by reducing the cross
product of two independent short vectors. We have
\[
 \max(|a|,|b|,|c|)\le C^2p^{1/3},\qquad
 av+bu+c\equiv0\pmod p.
\]
The absolute value of the expression on the left is
$O_C(p^{1/3+5/8})=o(p)$, so it vanishes as an integer.
If $a\ne0$ this is impossible because
$|bu+c|=O_C(p^{1/3+1/4})=o(v)$. Hence $a=0$ and
the normal is, up to sign, $(0,1,-u)$. Every lattice vector
of this plane outside the first coordinate axis has length at
least $u$, which exceeds $C p^{1/6}$ for large $p$.

For a shifted coset choose a target with residue equal to
the shift plus $q$, which is possible since $n\ge p$. It
is outside the coset. A plane spanned by three of its marks
through this target would have $q\in V_p$ by subtracting a
mark from the target. Differences of the three marks, divided
by $p$, give two independent integer steps of length at most
$\sqrt3\,n/p\le\sqrt3\,C'p^{1/6}$. Apply the first assertion
with $C=\sqrt3\,C'$.
\end{proof}

This shows that even targets away from the boundary can
present an arithmetic difficulty. When $n/p$ tends to
infinity the bad residue can be represented inside the
central half of the cube. The example concerns one entire
coset at one scale. It gives no lower bound on the number of
different shifts needed in an optimized simultaneous cover.

\section{Convex bodies and the location of the target}
\label{convex}

Several consequences illustrate which parts of the argument
need special features of the cube. We distinguish being in the
affine span from being in the convex hull. We continue to count
selected targets automatically in the definitions of the minima.
In the sparse regime the fixed-fraction construction below supplies
actual witnesses throughout an inner region.

\subsection{Changing the ambient shape}

Let $K\subseteq\R^d$ be a fixed compact convex set with nonempty
interior, and for each $n$ let $z_n\in\R^d$ be arbitrary. Put
\[
 X_n=(z_n+nK)\cap\Z^d .
\]
In this subsection and the next take the scales in
\eqref{scales}--\eqref{Wstar} with $n$ the dilation parameter.
Assume $2\le r\le n$ and $t\ge1$. The results are uniform in
the translations $z_n$ for $n$ sufficiently large depending
only on $K$.

\begin{corollary}\label{body}
For fixed $0<\theta<1$ one has
\begin{align*}
 M_\theta(X_n;r,t)&\asymp_{K,\theta} W_*,\\
 W_*\ll_K M_1(X_n;r,t)&\ll_K
    \min\{n^d,W L^{1-\alpha}\max(1,L/t)^\alpha\}.
\end{align*}
The same conclusions hold for ordinary witnesses with $r=2$.
In particular the first estimate holds for an arbitrary fixed
full-dimensional convex body without any rationality condition
on its boundary.
\end{corollary}
\begin{proof}
Fix $z\in K$ and $b,R>0$ so that
$B(z,b)\subseteq K\subseteq B(z,R)$. Translate $X_n$ by an
integer vector so that the continuous dilate lies in
$[1,n']^d$ with $n\le n'\le C_K n$. This is possible by
rounding the coordinate extrema of an enclosing cube outward.
The body contains a ball of radius at least $(b/C_K)n'$.
Apply Theorems~\ref{main} and \ref{full}. Replacing $n$ by
$n'$ changes $Y$ and $W$ by bounded factors and changes $L$
by at most a bounded additive amount. Since $L\ge1$ the
claimed estimates follow.
\end{proof}

The argument applies equally in a fixed full rank lattice
$\mathcal L$ with arbitrary coset. Indeed, write
$\mathcal L=B\Z^d$ using an invertible real matrix $B$.
Translating the coset to $\mathcal L$ and applying $B^{-1}$
takes the body to a translate of $nB^{-1}K$ and preserves
all affine incidences. No rational relation between $K$
and $\mathcal L$ is required.

\subsection{Convex hull witnesses for partial coverage}

Strengthen the grid problem by requiring that on each of
the $t$ witnessing flats the target belong to the convex hull
of the indicated grid. In the ordinary problem require a
simplex with $k+1$ selected vertices containing the target.
Membership on the relative boundary is allowed. Write
$M_\theta^{\rm hull}$ for the first minimum and
$M_\theta^{\rm simplex}$ for the second.

\begin{theorem}\label{hull}
With the notation above and fixed $0<\theta<1$,
\[
 M_\theta^{\rm hull}(X_n;r,t)\asymp_{K,\theta} W_* .
\]
The ordinary simplex version holds at $r=2$. Both assertions
hold also on $[n]^d$ with dimensional constants and dependence
on $\theta$.
\end{theorem}
\begin{proof}
The lower bounds follow by forgetting the convex hull requirement.
For the upper bound choose a fixed small $\lambda>0$ with
$(1-\lambda)^d>\theta$. Define
\[
 K'=(1-\lambda)K+\lambda z.
\]
Every point $y\in K'$ has $B(y,\lambda b)\subseteq K$. In fact
$y=(1-\lambda)v+\lambda z$ for $v\in K$, and the same convex
combination with any point of $B(z,b)$ stays in $K$.

The proportion of $X_n$ lying in $z_n+nK'$ tends to
$(1-\lambda)^d$ uniformly in the translation. Here is a direct
volume verification. A closed unit cube centered at a lattice
point lies within $\sqrt d/2$ of that point. If
$K_0=K-z$ then $B(0,b)\subseteq K_0$, so for
$c=\sqrt d/b$ and $n>c$,
\[
 (n-c)K_0+B(0,\sqrt d)\subseteq nK_0,\qquad
 nK_0+B(0,\sqrt d)\subseteq(n+c)K_0.
\]
Cover the inner body by the unit cubes of nearest integer
points after translation, and include every unit cube whose
center is in the middle body within the outer one. Their
interiors are disjoint. Thus the count is between
$(n-c)^d\vol K$ and $(n+c)^d\vol K$. The same reasoning
applies to $K'$, proving the proportion claim. Fix
$\theta_1$ strictly between $\theta$ and $(1-\lambda)^d$.
We may assume at least $\theta_1 |X_n|$ inner targets.

Use Proposition~\ref{key} for any fixed orientation and
\eqref{choice} with $a=t$. Take $S(u)$ to be the full residue
class in $X_n$ instead of its part in a single ball. The price
is still $O_K(W)$ by enclosure in a cube. Take any inner target
$Q$ and a successful direction $V$. As in Lemma~\ref{fit}
there is a point $y\in Q+V$ of the prescribed residue in
the ambient lattice, and there are independent steps
$w_i\in p\Gamma_V$ of length at most $C T p^{D/(dk)}$.
Write
\[
 Q-y=\sum_i a_i w_i,\qquad
 y_0=y+\sum_i\fl{a_i} w_i.
\]
The point $Q$ is in the cell
$y_0+\sum_i[0,1]w_i$, hence in the convex hull of
\[
 y_0+\sum_i\{0,\ldots,r-1\}w_i .
\]
Every point of this grid is within $kr C T p^{D/(dk)}$
of $Q$. By decreasing the constant in the choice of $p$
we make this less than $\lambda b n$. Therefore the entire
grid belongs to $S(u)$, with the required convex hull property.

For the ordinary simplex version, the unit cube $[0,1]^k$
is the union of simplices given by all orderings of the
coordinates. To see this directly, sort the coordinates in
decreasing order $a_{i_1}\ge\cdots\ge a_{i_k}$ of a point in
the unit cube. Use the vertices $0$ and
$e_{i_1}+\cdots+e_{i_j}$ for $1\le j\le k$, where $e_i$ are
the coordinate vectors. The coefficients in their convex
combination are $1-a_{i_1}$, the successive differences,
and $a_{i_k}$. They are nonnegative and sum to one. The
vertices are affinely independent. This applies to the
fractional coordinates of $Q-y$ and yields the required
selected simplex.

The probability estimate now holds at each inner target as
in Lemma~\ref{onearray}. Use a fixed number $m$ of independent
shifts with $(1-2^{-m})\theta_1\ge\theta$. The expected
number of successful inner targets is at least $\theta|X_n|$.
This suffices when $Y$ is larger than a constant depending on
the parameters. For bounded $Y$ select everything. For the
cube $[n]^d$ one can simply use the targets with each
coordinate between $1+\lambda n$ and $n-\lambda n$, for
$\lambda$ sufficiently small, then treat bounded $n$ by the
trivial selection.
\end{proof}

The same reasoning with the choices of Section~\ref{many}
serves every lattice point of $z_n+nK'$ at the full price in
\eqref{fullbound}, using only marks in $X_n$. The distinction
between $K'$ and $K$ is important. At an extreme point of
the convex hull of $X_n$, no convex combination of other
points can suffice.

\subsection{Progressions in rational polytopes}

For rational polytopes a finite decomposition permits us to
use Theorem~\ref{linefull} with no logarithmic loss, even for
full coverage. We give the argument for translated dilates,
where one must keep track of the cosets of the coordinate
lattice.

\begin{theorem}\label{polytope}
If $K$ is a full-dimensional rational polytope, then for all
large $n$, uniformly for $2\le r\le n$ and $z_n\in\R^d$,
\[
 A_r(X_n)\asymp_K P_r(X_n)
     \asymp_K n^{d(d-1)/(2d-1)}r^{d^2/(2d-1)} .
\]
Here $A_r$ and $P_r$ use the line conventions of
Section~\ref{lines} for the indicated finite target set.
\end{theorem}
\begin{proof}
Enclosure in an integer cube and the lower bound on the
population of $X_n$ give the arbitrary-collinearity lower bound
by Theorem~\ref{incidence}. We need only construct the
progression cover.

Cover $K$ by finitely many full-dimensional simplices with
vertices among the vertices of $K$. Indeed a convex combination
can be reduced to one on an affinely independent set by moving
its coefficients along an affine dependence until one vanishes.
Extend this smaller set to an affine basis using more vertices,
with zero coefficients as necessary. Thus the finitely many
possible simplices suffice.

For each such simplex, treat each of its vertices $u$ as a
possible base point. Let $B$ be the invertible rational matrix
of edge vectors from $u$ to the other vertices. Points of the
translated dilated simplex have the form
\[
 z_n+n u+B y,\qquad y_i\ge0,\quad \sum_i y_i\le n.
\]
The barycentric coefficient of at least one vertex is at least
$1/(d+1)$. Therefore for each base point it suffices to treat
$\sum_i y_i\le n-n/(d+1)$. The indices yielding integer points
are a translate of $B^{-1}\Z^d$. Since $B$ is rational there
is a positive integer $m$ such that $mB$ is integral.
Consequently $m\Z^d\subseteq B^{-1}\Z^d$ with finite index.
The translated lattice is the union of a bounded number,
depending only on $B$, of cosets
\[
 \xi+m\Z^d,\qquad \xi\in[0,m)^d.
\]
Only the offsets need change with $n,z_n$. In a fixed coset
write $y=\xi+m v$. Nonnegative $y$ is equivalent to
$v\in\Z_{\ge0}^d$.

Subdivide each nonnegative coordinate of $v$ into consecutive
integer intervals of length
\[
 q=\fl{\frac{n}{dm(d+1)}}.
\]
Keep each product of intervals meeting the restricted region
$\sum_i y_i\le n-n/(d+1)$. Within this product the sum can
increase by at most $dm(q-1)\le n/(d+1)$ from a point of the
restricted region. Hence the whole product maps to lattice
points of $X_n$. There are only $O_K(1)$ such products since
$q\asymp_K n$ and all relevant $v_i\le n/m$.

Each product is an invertible affine image of $[q]^d$ after
mapping to $X_n$. Apply Theorem~\ref{linefull} if $r\le q$.
The image of an arithmetic progression is an arithmetic
progression. If $r>q$, mark the entire product, since then
$r\gg_K n$ and the desired bound allows order $n^d$ marks.
The number of simplices, vertices, cosets and products is
bounded in terms of $K$. Their union gives the asserted
upper bound.
\end{proof}

For $d=3$ and $r=2$, Theorem~\ref{polytope} gives order
$n^{6/5}$ for line domination in dilates of every
full-dimensional lattice polytope. The affine subdivision
uses full dimension to obtain invertible charts. For a
lower-dimensional lattice segment the two endpoints already
suffice in the ordinary line problem when present.

\section{Exponents and remaining questions}\label{final}

Theorems~\ref{main} and \ref{full} allow both multiplicities
to grow as powers. Suppose
\[
 r=n^{\beta+o(1)},\qquad t=n^{\gamma+o(1)}
 \quad(0\le\beta\le1,\ \gamma\ge0).
\]
The full-coverage exponent on $[n]^d$ is
\begin{equation}\label{exp}
 \lim_{n\to\infty}\frac{\log M_1(G;r,t)}{\log n}
   =\min\left\{d,\frac{d(d-k)+kd^2\beta+d\gamma}{D}\right\}.
\end{equation}
Indeed the logarithmic term in \eqref{fullbound} contributes
$o(1)$ to this ratio since $Y\le n^{dk}$. At
$\gamma=dk(1-\beta)$ the two expressions agree. If $\gamma$
exceeds this value, $Y$ tends to zero and the lower bound
forces a positive fraction of the entire ambient grid to be
marked. At equality the exponent alone does not determine
whether the marked fraction tends to zero.

For orientation, the table gives the powers in $W$ before
truncation at $n^d$. In the ordinary problem suppress the
column for $r$.
\begin{center}
\begin{tabular}{ccrrrr}
\toprule
$d$ & $k$ & $D$ & power of $n$ & power of $r$ & power of $t$\\
\midrule
2 & 1 & 3  & $2/3$ & $4/3$ & $2/3$\\
3 & 1 & 5  & $6/5$ & $9/5$ & $3/5$\\
3 & 2 & 7  & $3/7$ & $18/7$ & $3/7$\\
4 & 1 & 7  & $12/7$ & $16/7$ & $4/7$\\
4 & 2 & 10 & $4/5$ & $16/5$ & $2/5$\\
4 & 3 & 13 & $4/13$ & $48/13$ & $4/13$\\
\bottomrule
\end{tabular}
\end{center}

Three questions remain particularly close to the proofs.

\paragraph{Full coverage by planes.}
Can the upper bound of Theorem~\ref{plane} be reduced to
$O(n^{3/7})$? Proposition~\ref{onecosetfail} shows why the
line recursion with its present one-array interior step does
not give this result. A bounded number of carefully chosen
shifts, possibly at different moduli, would suffice if they
could serve every residue and orientation simultaneously
in the construction of Section~\ref{ball}. The question
itself puts no restriction on the form of the selection.

\paragraph{Witnesses inside arbitrary dense subsets.}
Can the constants in the ordinary case of Theorem~\ref{dense}
be bounded as $\theta$ tends to one? Already in the plane with
$t=1$ this would address the first question of
\cite[Problem 12.3]{ganz}. For complete grids of growing side,
the present argument needs a density theorem at a fixed pattern
size. Corollary~\ref{holes} keeps uniformity in the pattern
size at the price of allowing holes.

\paragraph{Deletion and distinct directions.}
For $k>1$ the line-count estimate \eqref{linecrowd} controls
deletion of order $t^{1/k}$ marks in a construction serving
order $t$ directions at a target. What is the largest number
of deletions possible at the fixed-fraction price $O(W)$ in
the sparse range? One can ask this even for ordinary planes
in dimension three. An improved estimate would need to
account for which points along a common intersection line are
actually used in the witnesses.

\end{document}